\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,hmargin=.92in,top=.83in,bottom=.86in,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,indentfirst,xcolor,tikz,multicol}
\usetikzlibrary{arrows.meta}
\definecolor{key}{RGB}{171,18,66}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Adjacent Vertex Distinguishing Edge Coloring for Graphs with Large Constant Maximum Degree}}
\newcommand{\term}[1]{{\normalfont\bfseries\color{key}#1}}
\newcommand{\D}{\Delta}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.6em}}
\newcommand\papertoc{\section*{\large Contents}\vspace{-10pt}\begin{multicols}{2}\small\setlength{\parskip}{3pt}\@starttoc{toc}\end{multicols}}
\makeatother
\begin{document}
\begin{center}
{\LARGE A Proof of the Adjacent Vertex Distinguishing\\[4pt]
Edge Coloring Conjecture for Graphs with\\[4pt]
Large Constant Maximum Degree\par}
\vspace{10pt}
{\large Min Chen\footnote{School of Mathematical Sciences, Zhejiang Normal University, 688 Yingbin Road, Jinhua, Zhejiang 321004, P.R. China. Email: \href{mailto:chenmin@zjnu.cn}{\texttt{chenmin@zjnu.cn}}.}
~~~~\large Bo Ning\footnote{College of Computer Science, Nankai University, Tianjin 300350, P.R. China. Email: \href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}.}
~~~~\large Ganchao Zhang\footnote{College of Cryptology and Cyber Security, Nankai University, Tianjin 300350, P.R. China. Email: \href{mailto:ganchao.zhang@mail.nankai.edu.cn}{\texttt{ganchao.zhang@mail.nankai.edu.cn} (G. Zhang)}.}
\par}
\vspace{8pt}

January 4, 2027
\end{center}
\vspace{10pt}
\begin{abstract}
A proper edge coloring of a graph is adjacent vertex distinguishing if no two adjacent vertices are incident with the same set of colors. Zhang, Liu and Wang conjectured that $\Delta+2$ colors suffice for every graph of maximum degree $\Delta$ in which each component has at least six vertices. We give a proof for graphs without isolated edges and with $\Delta\ge2\cdot10^8$.
\end{abstract}
\papertoc
\newpage
\section{Introduction}
A proper edge coloring of a graph $G$ assigns different colors to edges with a common end. The \term{palette} of a vertex is the set of colors on its incident edges. A proper edge coloring is \term{adjacent vertex distinguishing} if adjacent vertices have different palettes. The least number of colors in such a coloring is denoted by $\chi'_a(G)$. We write $\D=\D(G)$.

How many colors beyond those needed for a proper edge coloring are necessary to distinguish neighbors? The difference between distinguishing all vertices and distinguishing only neighbors is already apparent on a cycle. With $q$ colors a vertex of degree two can have only $\binom q2$ different palettes. Thus distinguishing all vertices of an $n$-cycle requires $\binom q2\ge n$. To distinguish neighbors, on the other hand, it suffices that any three consecutive edges receive different colors. This can be done with at most five colors, independently of $n$.

The first of these problems was studied by Burris and Schelp~\cite{BS}. Let $n_i$ be the number of vertices of degree $i$, and let $k(G)$ be the least nonnegative integer $q$ such that $n_i\le\binom qi$ for every $i$. In 1997 they conjectured that $k(G)+1$ colors suffice to distinguish all vertices of any graph with no isolated edge and at most one isolated vertex. Gao, He and Shan~\cite[Theorem 1.2]{GHS} give a proof of this conjecture. Their bound gives $\D+2$ colors whenever $k(G)\le\D+1$. But even among regular graphs of fixed degree the parameter $k(G)$ is unbounded as the order increases. For the problem of distinguishing neighbors, it is natural to seek a bound in terms of the maximum degree alone.

In 2002, Zhang, Liu and Wang~\cite{Z} introduced the latter problem under the name of adjacent strong edge coloring and proposed the following bound.
\begin{conjecture}[Zhang, Liu and Wang~\cite{Z}]\label{conj}
If each component of a graph $G$ has order at least six, then $\chi'_a(G)\le\D(G)+2$.
\end{conjecture}
The ends of an isolated edge cannot be distinguished. On $C_5$ every two edges belong to a sequence of three consecutive edges, so five colors are necessary. The usual connected formulation of Conjecture~\ref{conj} excludes $K_2$ and $C_5$; see, for example, Hatami~\cite[Conjecture A]{H}. A component isomorphic to $C_5$ causes no difficulty when $\D(G)\ge3$.

The additive term two is necessary for arbitrarily large $\D$. In a proper edge coloring with $\D+1$ colors, each vertex of degree $\D$ misses just one color. On a complete graph of even order $n$ these missing colors would have to be distinct, but each color misses an even number of vertices. There is a different obstruction on $K_{d,d}$. Each color meets the same number of vertices in both parts. With $d+1$ colors, a color missing at one vertex would also be missing at a neighbor, and both would have the same palette. Thus even a bipartite graph admitting a proper $\D$-edge coloring may require both additional colors.

Balister, Gy\H ori, Lehel and Schelp~\cite{BGLS} proved the bound $\D+2$ for bipartite graphs and for graphs of maximum degree three without isolated edges. In particular their result gives $\chi'_a(K_{d,d})=d+2$ for $d\ge2$. For regular graphs the distinction between $\D+1$ and $\D+2$ is especially natural, since every edge requires a comparison. Greenhill and Ruci\'nski~\cite{GR} proved that for every fixed $d\ge4$ a random $d$-regular graph asymptotically almost surely admits such a coloring with $\lceil3d/2\rceil$ colors, confirming the conjectured bound for almost all $4$-regular graphs. For powers of cycles, Gravier, Signargout and Slimani~\cite{GSS} obtained the smaller value: for each fixed $r\ge1$ and all sufficiently large $n$, they proved $\chi'_a(C_n^r)=2r+1$ if $r\not\equiv1\pmod6$ or $3\mid n$.

The condition on adjacent vertices can also be imposed at larger distances. Akbari, Bidkhori and Nosrati~\cite{ABN} considered proper edge colorings that distinguish any two vertices at distance at most $r$. For a tree of order at least three, they showed that $\D+1$ colors suffice even for $r=2$. The same question for general graphs behaves differently. A vertex with $d$ leaf neighbors forces $d$ distinct singleton palettes at distance two. More generally, vertices of degree $i$ in a set of diameter at most two need as many distinct $i$-subsets as there are such vertices. For $r=1$ the corresponding restriction applies only within cliques.

On sparse graphs one may sometimes determine the index from the vertices of maximum degree. If two such vertices are adjacent, a proper $\D$-edge coloring gives both the full palette. Wang and Huang~\cite{WH} showed that for planar graphs without isolated edges and with $\D\ge16$, this is the only obstruction to using $\D$ colors, and $\D+1$ colors always suffice. Huo, Li and Wang~\cite{HLW} obtained the same characterization for $\D\ge13$. For the bound $\D+2$, Huang, Cai, Wang and Huo~\cite{HCWH} reached $\D\ge10$. Without assuming planarity, Wang, Cheng, Luo and Mulley~\cite{WCLM} proved the bound $\max\{6,\D+1\}$ for $2$-degenerate graphs without isolated edges.

Two related problems make additional demands on the coloring. In the list version, each edge must receive a color from its own list. Kwa\'sny and Przyby\l o~\cite[Theorem 1]{KP} showed that lists of size $\D+O(\sqrt\D\,\log^4\D)$ suffice for graphs without isolated edges. For planar graphs, Cheng, Wang and Wang~\cite{CWW} proved the list bound $\max\{13,\D+2\}$. In the sum version of Flandrin, Marczyk, Przyby\l o, Sacl\'e and Wo\'zniak~\cite{F}, the colors are integers and the sums at adjacent vertices must differ. They conjectured that the colors $1,\ldots,\D+2$ suffice for a connected graph other than $K_2$ or $C_5$. Przyby\l o~\cite{P} obtained the bound $\D+O(\sqrt\D)$ for large $\D$. Distinct sums imply distinct palettes; the converse fails even when the two palettes differ in only two entries each. Our proof uses a common set of colors and distinguishes sets, not sums.

For ordinary adjacent vertex distinguishing colorings, one may ask for an estimate valid at \emph{every} maximum degree, or allow a lower bound on $\D$ and seek a small additive term. For the first question, Akbari, Bidkhori and Nosrati~\cite{ABN} proved the bound $3\D$ for graphs without isolated edges. L. Zhang, Wang and Lih~\cite{ZWL} obtained $\frac52(\D+2)$ by an edge partition argument. These estimates apply also to degrees for which a large-degree argument gives no information.

For general graphs the first bounds close to $\D$ took a different form. Balister, Gy\H ori, Lehel and Schelp~\cite{BGLS} proved that $\chi'_a(G)\le\D+O(\log\chi(G))$ when $G$ has no isolated edge. Their estimate gives a bounded additive term on every class of bounded chromatic number. In 2005 Hatami~\cite[Theorem 1]{H} removed the dependence of this term on the chromatic number. Using the Lov\'asz Local Lemma of Erd\H os and Lov\'asz~\cite{EL}, he proved that $\D+300$ colors suffice when $\D>10^{20}$. In 2020 Joret and Lochet~\cite[Theorem 2]{JL} reduced the bound to $\D+19$ for sufficiently large $\D$ by an entropy compression argument.

In the proof of his bound, Hatami~\cite{H} contracts certain isolated edges of the subgraph induced by vertices of small degree, and then works in a multigraph. Joret and Lochet~\cite[Section 2]{JL} use the contraction only to obtain an initial coloring. They return to the original graph before selecting edges for recoloring. We follow the latter approach, with one additional requirement: at the time of expansion no color should be missing at too many neighbors of large degree. It is important to enforce this condition before expanding the contracted edges, since later interchanges could destroy the distinction at their ends.

In both proofs one starts with a proper edge coloring and sets aside certain edges for recoloring. If the sets of colors remaining at two vertices are different, using only new colors on the edges set aside preserves that distinction. The number of new colors needed, however, depends on the maximum number of edges set aside at any vertex. With only one color available beyond Vizing's bound~\cite{Viz}, these edges must form a matching. Recoloring a matching edge removes the same color at its two ends. Thus this operation alone cannot distinguish those ends if their palettes were equal.

We prove the following result, with no restriction on the order of the graph.

\begin{theorem}\label{main}
There exists an absolute constant $\D_0$ such that every graph $G$ of maximum degree $\D\ge\D_0$ without an isolated edge satisfies $\chi'_a(G)\le\D+2$.
\end{theorem}

We shall show in Section~\ref{bound} that one may take $\D_0=2\cdot10^8$. We have not sought to optimize $\D_0$, as we believe that the next significant step is to settle the conjecture in full. No assumption is made on the minimum degree or on the order of any component.

\subsection{Sketch of the proof}
We start with a proper $(\Delta+1)$-edge coloring and reserve the last color for a matching. To see which matching to choose, consider an edge $uv$ whose ends have the same degree and whose palettes must be distinguished at this step. If their palettes are equal, the matching must cover at least one of $u,v$ but must not contain $uv$. If the two palettes differ, the only way to destroy the distinction is to recolor two disjoint edges, one at each end, that remove precisely the colors in which the palettes differ. Thus there are two questions. Which vertices must the matching cover? Which pairs of edges must it avoid?

For vertices whose degrees are close to $\Delta$, both questions turn on the same estimate. We first arrange that in every neighborhood only $O(\log\Delta)$ such vertices miss any given color. For example, fix an edge $e$ at $u$ of color $i$. If recoloring $e$ and a disjoint edge at $v$ makes two unequal palettes equal, then $i$ was missing at $v$. There are few choices for $v$, and each determines at most one edge at $v$. Equal palettes lead to a different question. We need many high vertices in each sufficiently dense neighborhood that can safely be left uncovered. A worst-case bound on the number of equal palettes at one vertex gives too little information for this purpose.

The proof of the Total Coloring Conjecture by Chen, Folz and Shan~\cite[Section 8, Step 2]{TC} suggests how to distribute the missing colors. The conclusion of their theorem alone does not suffice: at a vertex of degree $\Delta$ the two colors missing on its incident edges are the vertex color and one unused color, and adjacent vertices can exchange these roles. We use their interchanges on two-colored paths. A path may be long, but only its ends can change palettes. Before dividing the colors into smaller and smaller sets, we balance the numbers of missing colors in blocks of equal size. Ordering the reflections by decreasing powers of two makes the errors in the early rounds cancel over complete periods.

When a color is missing at a vertex, we follow the part containing it through the successive splits. At vertices missing just one active color we can start comparing the marked parts much earlier. For the other vertices we wait until two parts each contain just one missing color and then follow both parts. At each split we estimate how many neighbors still agree. Instead of bounding the largest such number, we keep a lower bound on a sum of reciprocal degrees in each neighborhood. At the final split these reciprocals are the probabilities that vertices are local minima in a random ordering. This supplies an independent set of vertices that need not be covered.

There is a different difficulty at vertices of degree about $\Delta/2$. Two such vertices with nearly equal palettes have many common missing colors. We reserve a subgraph of bounded degree on which we can later use these colors. Changing the color of an isolated edge of this subgraph cannot by itself distinguish its ends. We may have to cover one of its ends by the matching. Even asking for one end of each of many independent edges may exhaust the capacity of a neighborhood. We permute colors on stars so that among the neighbors still requiring attention, the $j$th smallest degree is at least $j$. Summing the reciprocals of these degrees allows us to choose the matching.

We separate the choice of the candidate edges from the final selection, as in the proof of the Linear Arboricity Conjecture by Chen, Folz and Shan~\cite{LA}. Form a graph on the eligible edges, joining two if they are forbidden together. Shearer's distribution~\cite{Sh} selects an independent set, with mutually independent choices on each star. We keep the entire graph rather than passing to a bipartite subgraph. To apply the prescribed-set form of Tutte's theorem~\cite[Lemma 2.2]{AHJKM}, we let each required vertex distribute one unit equally among its selected neighbors. We estimate the total error from substituting mean degrees for actual degrees in each neighborhood. This costs less than charging every neighbor its worst possible error.

Once the matching has received the last color, only two disjoint sets of edges need further attention. We count the extensions of partial colorings on each set. If an extension fails, deleting several edges at one vertex leaves enough information to recover their colors up to order. We count only a prescribed number of extensions at the new edge, even when it has many more available colors. This saves a factor of order $\Delta/\log\Delta$ in the last estimate.

\subsection{Notation}
We follow Bondy and Murty~\cite{BM} for graph-theoretic notation. All graphs are finite and simple unless otherwise stated. Let $G=(V,E)$, where $V=V(G)$ and $E=E(G)$. For $v\in V$, we denote its neighbor set and degree by $N_G(v)$ and $d_G(v)$, respectively. We omit the subscript when it is clear from the context. For $X\subseteq V$, $G[X]$ is the subgraph induced by $X$, and $\partial_G(X)$ is the set of edges with exactly one end in $X$. We write $\partial_G(v)$ for $\partial_G(\{v\})$. For $F\subseteq E$, $G-F$ denotes the spanning subgraph obtained by deleting the edges in $F$. An edge is \term{isolated} if it forms a component of $G$. A matching covers a vertex if one of its edges is incident with that vertex.

We count parallel edges separately in computing degrees. For a partial edge coloring $\psi$ of $G$ with colors in $[q]=\{1,\ldots,q\}$, put
\[
 S_\psi(v)=\{\psi(e):e\in\partial_G(v)\text{ and } e\text{ is colored}\}.
\]

The colors in $[q]\setminus S_\psi(v)$ are \term{missing} at $v$. All logarithms are natural unless the base is indicated.

\subsection{Organization of the remainder of the paper}
In Section~\ref{reduction}, we deduce Theorem~\ref{main} from three auxiliary results and collect the probability and matching lemmas needed to prove them. Section~\ref{prep} constructs the initial coloring and sets aside edges at the middle vertices. Section~\ref{selection} chooses the matching for the last color. Section~\ref{finish} completes the coloring. We verify the bound on $\D_0$ in Section~\ref{bound}. Figure~\ref{fig} shows the dependencies.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=black!45,rounded corners=2pt,inner sep=3.5pt},>=Stealth]
\node[box] (main) at (0,2.6) {Theorem \ref{main}};
\node[box] (a) at (-4.4,1.3){Theorem \ref{tprep}};
\node[box] (b) at (0,1.3){Theorem \ref{tsel}};
\node[box] (c) at (4.4,1.3){Theorem \ref{tfin}};
\node[box] (d) at (-5.55,0){Lemma \ref{balance}};
\node[box] (e) at (-3.05,0){Star recoloring};
\node[box] (f) at (-.55,0){Choice of $T$};
\node[box] (g) at (1.9,0){Lemma \ref{sample}};
\node[box] (h) at (1.9,-1.05){Lemma \ref{few}};
\node[box] (j) at (4.65,0){Lemma \ref{ext}};
\foreach \x/\y in {a/main,b/main,c/main,d/a,e/a,f/b,g/b,h/g,j/c}{\draw[->] (\x)--(\y);}
\draw[->] (d) to[bend right=18] (f);
\end{tikzpicture}
\caption{An arrow points to the result in which the indicated step is used. The preliminary results are omitted.}\label{fig}
\end{figure}

\section{Proof of the main theorem and preliminary results}\label{reduction}
In this section, we shall deduce Theorem~\ref{main} from three auxiliary theorems. We shall then give the probability estimates and the matching criterion used in their proofs.

\subsection{Proof of Theorem \texorpdfstring{\ref{main}}{1.2}}
Let $G$ satisfy the hypotheses of Theorem~\ref{main}. Write $t=\log\D$ and put $k=\max\{12,\lceil t/2\rceil\}$. Throughout the proof let
\[
 q=\D+1,\qquad a=12k+7,\qquad B=\lceil50t\rceil,\qquad \eps=0.0001.
\]
We assume $\D\ge2\cdot10^8$ throughout. Every terminating decimal denotes the corresponding exact rational number. A vertex is \term{small} if $d(v)<(1/2-\eps)\D$, \term{high} if $d(v)\ge\D-a$, and \term{middle} otherwise. Write $A$ and $K$ for the sets of small and high vertices.

We use the estimates $a/\D\le\eps$ and $2(B+k)/\D\le\eps$ below. All numerical conditions, including those in the applications of the local lemma, are verified in Section~\ref{bound}.
For any two palettes $S,T$ of equal size, $|S\setminus T|=|T\setminus S|$. Given a proper edge coloring $\ph$ with colors in $[q]$, call an edge $uv$ between middle vertices \term{close} if $d(u)=d(v)$ and
\[
 |S_\ph(u)\setminus S_\ph(v)|\le 2k+6 .
\]
Closeness always refers to $\ph$, including after subsequent changes. Let $G_1$ be a spanning subgraph of $G$, maximal subject to $\D(G_1)\le k$ and the condition that every edge of $G_1$ is close. Write $I$ for the matching of isolated edges of $G_1$, and put $G_1'=G_1-I$. If $uv$ is close and $d_{G_1}(u),d_{G_1}(v)<k$, then $uv\in E(G_1)$.

\begin{theorem}\label{tprep}
One can choose a proper edge coloring $\ph$ with colors in $[q]$, a maximal subgraph $G_1$ as specified above, and a second proper edge coloring $\ph_0$ with colors in $[q]$ so that the following hold. Write $S_0(v)=S_{\ph_0}(v)$.
\begin{enumerate}
\item At every middle vertex $v$, $|S_\ph(v)\setminus S_0(v)|\le1$.
\item If $uv$ is an isolated edge of $G[A]$, then $S_0(u)\cap S_0(v)=\{\ph_0(uv)\}$.
\item For every $v$ and $i\in[q]$, at most $B$ neighbors of $v$ in $K$ miss $i$ under $\ph_0$. Among these neighbors at most $26t$ have degree at least $\D-19$. Moreover there is a set $T\subseteq K$ such that adjacent vertices of $T$ have distinct palettes under $\ph_0$ and 
\[
 |N(v)\cap T|\ge0.2536|N(v)\cap K|-0.0195\D
\]
for every $v$.
\item Let $I_0=\{uv\in I:S_0(u)=S_0(v)\}$ and let $U$ be the set of ends of edges in $I_0$. For every vertex $v$ and integer $j\ge0$,
\[
 |\{u\in N_G(v)\cap U:d_G(u)\le j\}|\le j.
\]
\end{enumerate}
\end{theorem}
The next result deals with the high vertices and precisely those isolated edges for which the final recoloring will not change either palette.

\begin{theorem}\label{tsel}
Given the objects of Theorem~\ref{tprep}, there is a matching $M$ disjoint from $E(G_1)$ such that changing the color of each edge in $M$ to $q+1$ distinguishes the ends of every edge of $G[K]$, every edge of $I$, and every isolated edge of $G[A]$.
\end{theorem}
\begin{theorem}\label{tfin}
For every matching $M$ satisfying Theorem~\ref{tsel}, the resulting coloring can be made adjacent vertex distinguishing by recoloring only the edges of $G_1'$ and the non-isolated edges of $G[A]$, using colors from $[q+1]$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{main}]
Apply Theorems~\ref{tprep} and~\ref{tsel} in order. The new color gives a proper coloring since $M$ is a matching. Neither end of an edge of $I$ is incident with an edge of $G_1'$. Similarly, the ends of an isolated edge of $G[A]$ are incident with no other edge of $G[A]$. Thus the changes in Theorem~\ref{tfin} preserve all distinctions obtained in Theorem~\ref{tsel}. Edges between different degree ranges are distinguished in every proper coloring. The resulting coloring uses at most $q+1=\D+2$ colors.
\end{proof}

\subsection{Probability estimates}
We shall use Markov's inequality~\cite[Lemma 1.6.7]{Doerr} and the following two estimates of Hoeffding~\cite[Theorem 2 and (4.16)]{Hoeff}. If $X=\sum_j X_j$, where the $X_j$ are independent and $X_j$ takes values in an interval of length $c_j$, then
\[
 \Pr(|X-\mathbb E X|\ge s)\le 2\exp\left(-\frac{2s^2}{\sum_j c_j^2}\right),\qquad
 \mathbb E e^{\theta(X_j-\mathbb E X_j)}\le e^{\theta^2c_j^2/8}.
\]
Here $s>0$, $\theta\in\mathbb R$, and the factor two may be omitted for a single tail. We omit deterministic tests.

For independent random variables $0\le X_j\le b$ with $b>0$, put $X=\sum_j X_j$ and $\mu=\mathbb E X>0$. Applying the Chernoff bounds in Doerr~\cite[Theorems 1.10.1 and 1.10.5, (1.10.3) and (1.10.12)]{Doerr} to $X/b$ gives
\begin{equation}\label{weighttail}
 \Pr(X\le\mu-s)\le e^{-s^2/(2b\mu)},\qquad
 \Pr(X\ge\mu+s)\le e^{-s^2/(2b\mu+2bs/3)} \quad(s>0).
\end{equation}
The relative deviation in both estimates is $s/\mu$. The lower tail is empty when $s>\mu$.

We use the following form of the Lov\'asz Local Lemma. In a dependency graph each event is independent of the family of events outside its closed neighborhood.
\begin{lemma}[Alon and Spencer~{\cite[Lemma 5.1.1 and Corollary 5.1.2]{AS}}]\label{lll}
Let $\mathcal A$ be a finite family of events with a dependency graph. If there exist $x_A\in(0,1)$ such that 
\[
 \Pr(A)\le x_A\prod_{A'\sim A}(1-x_{A'})
\]
 for every $A\in\mathcal A$, then with positive probability none occurs. In particular, it suffices that all probabilities be at most $p$, all closed neighborhoods have size at most $d$, and $epd\le1$.
\end{lemma}
In the symmetric form $d$ counts the event itself. For events determined by independent trials, we join two events whenever they use a common trial.

\subsection{Functions of independent trials}
We shall need concentration for sums whose summands need not be independent. A family of functions of independent trials is \term{read-$r$} if each trial occurs in at most $r$ functions. For nonnegative functions $Y_j$ in such a family, Finner's inequality~\cite{Fin}, in the form of Pelekis, Ramon and Wang~\cite[Theorem 2.1]{PRW}, gives
\begin{equation}\label{finner}
 \mathbb E\prod_j Y_j\le\prod_j(\mathbb E Y_j^r)^{1/r}.
\end{equation}
Indeed the sets of trials used by the functions admit the fractional matching assigning weight $1/r$ to each set, counting repetitions. One may give each function an additional private trial to make these sets distinct.

Let $X=\sum_{j=1}^m X_j$, where $0\le X_j\le1$ form a read-$r$ family, and put $\mu=\mathbb E X$. For $s>0$ we use
\begin{equation}\label{read}
 \Pr(|X-\mu|>s)\le 2\exp\left(-\frac{s^2}{r(2\mu+2s/3)}\right).
\end{equation}
For the corresponding entropy bound for indicators see Gavinsky et al.~\cite[Theorem 1.1]{GLSS}. To specify the factor $r$ for bounded variables, apply~\eqref{finner} to $Y_j=\exp(\theta(X_j-\mathbb E X_j)/r)$. For either sign of the deviation, the exponential Markov bound is then at most
\[
 \left(e^{-|\theta|s}\prod_j \mathbb E e^{\theta(X_j-\mathbb E X_j)}\right)^{1/r}.
\]
The expression inside the parentheses is the exponential bound for independent copies with the same marginals. Thus the Chernoff estimates used in~\eqref{weighttail} with $b=1$ have their exponents divided by $r$, giving~\eqref{read}. We also use the one-sided bound $\exp(-2s^2/(rm))$ of Pelekis, Ramon and Wang~\cite[Theorem 2.8, uniform weights]{PRW}. Indeed, even with constant summands,~\eqref{finner} and Hoeffding's lemma give $\mathbb E e^{\theta(X-\mu)}\le\prod_{j=1}^m(\mathbb E e^{r\theta(X_j-\mathbb E X_j)})^{1/r}\le e^{mr\theta^2/8}$. For $m>0$, apply Markov's inequality with $\theta=\pm4s/(mr)$ for the upper and lower tails, respectively.

\subsection{A random independent set}
We shall choose edges by applying the following form of Shearer's result~\cite{Sh} to a graph whose vertices are edges. We need independence between two whole sets of choices, not just pairwise independence.
\begin{lemma}[Holroyd and Liggett~{\cite[Lemma 23 and (26)]{HL}}]\label{shear}
Let $G$ be a graph of maximum degree at most $d$, where $d\ge1$ is an integer. For $0<p\le1/(e(d+1))$, there exists a random independent set $Z$ in $G$ such that $\Pr(v\in Z)=p$ for every $v$. If $U$ and $W$ are disjoint and no edge joins them, then $Z\cap U$ and $Z\cap W$ are independent. In particular, the indicators on each independent set are mutually independent.
\end{lemma}
To apply the bound for infinite connected graphs, join a vertex of each component by an edge to the initial vertex of a separate infinite ray. Use independent processes on the resulting components. The maximum degree is at most $d+1$. The lower bound in~\cite[(26)]{HL} is therefore at least $d^d/(d+1)^{d+1}\ge1/(e(d+1))$. Restrict the process to the original vertices. For an independent set $I$, the stated independence gives $\Pr(I\subseteq Z)=p^{|I|}$.

We record the conditional estimate needed in Section~\ref{selection}. For $c_i\ge0$ put $X=\sum_{i\in V(G)}c_i\mathbf 1_{\{i\in Z\}}$, $\mu=p\sum_i c_i$ and $\sigma^2=p\sum_i c_i^2>0$. We claim that
\begin{equation}\label{shearlower}
 \Pr(X\le\mu-s)\le\exp(-s^2/(2\sigma^2))\qquad(s>0).
\end{equation}
Moreover, this remains true conditional on $I\subseteq Z$ whenever $I$ is independent and the vertices with positive coefficients lie outside $I$ and have no neighbor in $I$. This last assertion follows from Lemma~\ref{shear} since conditioning does not change the joint distribution on these vertices.

For the unconditional bound let $P(U)=\Pr(Z\cap U=\varnothing)$. If $i\in U$ is selected, its neighbors are excluded, and the remaining choices outside $\{i\}\cup N_G(i)$ are independent of this selection. Thus
\[
 P(U)=P(U\setminus\{i\})-pP(U\setminus(\{i\}\cup N_G(i)))
 \le(1-p)P(U\setminus\{i\}).
\]
Consequently $P(U)\le(1-p)^{|U|}$. For $\theta>0$, expand
\[
 e^{-\theta X}=\prod_{i\in V(G)}
 \bigl(e^{-\theta c_i}+(1-e^{-\theta c_i})\mathbf 1_{\{i\notin Z\}}\bigr).
\]
 All coefficients are nonnegative, so
\[
 \mathbb E e^{-\theta X}\le\prod_i(1-p+pe^{-\theta c_i})
 \le\exp(-\theta\mu+\theta^2\sigma^2/2),
\]
where we used $e^{-x}\le1-x+x^2/2$ for $x\ge0$. Markov's inequality with $\theta=s/\sigma^2$ gives~\eqref{shearlower}.

\subsection{A matching covering prescribed vertices}
We shall use the following degree condition to find a matching covering all the prescribed vertices. The hypothesis is local, whereas the criterion of Akbari et al.~\cite[Lemma 2.2]{AHJKM} involves each set of deleted vertices.
\begin{lemma}\label{hall}
Let $G$ be a graph, $W\subseteq V(G)$ and $0<\eta<1$. If $d_G(u)\ge 1/\eta$ for $u\in W$ and
\[
 \sum_{u\in N_G(v)\cap W}1/d_G(u)\le1-\eta
 \qquad(v\in V(G)),
\]
then $G$ has a matching covering $W$.
\end{lemma}
\begin{proof}
Each vertex in $W$ sends one unit equally to its neighbors. Fix $S\subseteq V(G)$ and let $C$ be a component of $G-S$ of order $r$ with $V(C)\subseteq W$. At most $(1-\eta)r$ units stay in $C$, so $C$ sends at least one unit to $S$ if $r\ge1/\eta$. If $r\le1/\eta$, it sends at least $r(1-(r-1)\eta)=1+(r-1)(1-r\eta)\ge1$. Thus at most $|S|$ such components occur.

In particular, for each $S\subseteq V(G)$, at most $|S|$ odd components of $G-S$ have all their vertices in $W$. By Akbari et al.~\cite[Lemma 2.2]{AHJKM}, $G$ has a matching covering $W$.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{tprep}}{2.1}}\label{prep}
In this section, we shall construct the two colorings in Theorem~\ref{tprep}. The first distributes the missing colors at high vertices. The second changes only the palettes of certain middle vertices.
\subsection{Coloring the contracted graph}
Following Hatami~\cite{H} and Joret and Lochet~\cite[Section 2]{JL}, we contract each isolated edge of $G[A]$ and delete the loop it produces. We show that the resulting multigraph admits a proper edge coloring with $q=\D+1$ colors. We need to save one color over the multigraph bound of Vizing~\cite{Viz}.

If $uv$ is contracted, its new vertex has degree $d_G(u)+d_G(v)-2<(1-2\eps)\D-2$. Distinct contracted vertices are nonadjacent, since the corresponding edges are components of $G[A]$. Every parallel pair therefore has exactly one contracted end and no multiplicity exceeds two. Uncontracted vertices retain their degrees, with parallel edges counted separately.

Denote the resulting multigraph by $G_0$. We apply the Local Fan Inequality of Conley, Greb\'ik and Pikhurko~\cite[Theorem 4(e), (5)]{CGP}. Write $\pi(x,z)$ for the multiplicity of $xz$ in $G_0$ and $\pi(z)$ for the largest multiplicity at $z$, taken to be zero at an isolated vertex. For every uncontracted vertex $x$ and each neighbor $z$ of $x$ we have
\begin{equation}\label{fanbound}
 d_{G_0}(z)+\pi(x,z)\le q.
\end{equation}
Indeed, if $z$ is uncontracted, then $\pi(x,z)=1$ and $d_{G_0}(z)\le\D$. Otherwise $\pi(x,z)\le2$ and $d_{G_0}(z)\le\D-2$.

For clarity, a partial proper coloring from $[q]$ is local if the color of each colored edge is at most $d_{G_0}(z)+\pi(z)$ at some end $z$ of that edge. Among such colorings choose $\psi$ minimizing the total number, over all $z$, of missing colors at $z$ not exceeding $d_{G_0}(z)+\pi(z)$. The empty coloring is allowed. This is the potential of~\cite[Section 2]{CGP}, so $\psi$ admits no improving Vizing chain.

Suppose an edge is uncolored. It has an uncontracted end $x$. Take a maximal multifan at $x$ starting with this edge, as in~\cite[Section 3]{CGP}. Let $Y$ be the set of its distinct other ends and let $m_z$ count its edges from $x$ to $z$. Such a fan exists since the single uncolored edge starts one and the edges are distinct. As $\D(G_0)\le q$, the cited inequality gives
\[
 1\le\sum_{z\in Y}\bigl(m_z-\min\{q,d_{G_0}(z)+\pi(z)\}+|S_\psi(z)|\bigr).
\]
But $m_z\le\pi(x,z)\le\pi(z)$ and $|S_\psi(z)|\le d_{G_0}(z)$. By~\eqref{fanbound} each summand is nonpositive, a contradiction. Hence $\psi$ colors every edge of $G_0$.

\subsection{Distributing the missing colors}
We shall prove the following lemma. The two-color interchanges are those of Chen, Folz and Shan~\cite[Section 8, Step 2]{TC}. To obtain the explicit threshold in Section~\ref{bound}, we first balance several blocks of equal size before successively halving any one of them.

\begin{lemma}\label{balance}
There is a proper edge coloring $\ph$ with colors in $[q]$ such that $S_\ph(u)\cap S_\ph(v)=\{\ph(uv)\}$ for every isolated edge $uv$ of $G[A]$, and
\begin{equation}\label{miss}
 |\{u\in N_G(v)\cap K:i\notin S_\ph(u)\}|\le B
 \qquad(v\in V(G),\ i\in[q]).
\end{equation}
If in~\eqref{miss} we count only the vertices $u$ with $d_G(u)\ge\D-19$, the bound improves to $26t$. Moreover, there is a set $T\subseteq K$ with distinct palettes at adjacent members and
\begin{equation}\label{samepalette}
 |N_G(v)\cap T|\ge0.2536|N_G(v)\cap K|-0.0195\D\qquad(v\in V(G)).
\end{equation}
\end{lemma}

\begin{proof}
We retain the coloring of the contracted multigraph for the moment. The sets to be tested are $X_v=N_G(v)\cap K$, indexed by the vertices of the \emph{original} graph, including vertices that have been identified. Each $X_v$ consists of uncontracted vertices. Each high vertex belongs to at most $\D$ of these sets, and misses at most $q-(\D-a)=a+1$ colors. For a set of colors $C$, let $m_v(C)$ be the number of pairs $(u,i)$ with $u\in X_v$ and $i\in C$ missing at $u$. In particular,
\begin{equation}\label{totalmiss}
 m_v([q])\le\D(a+1).
\end{equation}
We first describe one interchange operation. Suppose that two disjoint sets of colors of the same size are paired by a bijection. For each pair $i,j$, the subgraph formed by the edges of colors $i$ and $j$ has maximum degree two. Independently for each nontrivial path component, interchange $i$ and $j$ on the whole component with probability $1/2$. This includes a component consisting of one edge. Leave cycles unchanged, including cycles of length two formed by parallel edges. An internal vertex still sees both colors. An end sees just one and, since the component is maximal, the other color was missing there. Thus the interchange preserves properness. Disjoint pairs of colors can be treated simultaneously.

Let $C$ be the union of the two sets and $m=m_v(C)$. The number missing in either set after the interchanges has expectation $m/2$. A vertex missing both members of a pair contributes one to each count deterministically. For a vertex missing only one member, the two outcomes are equiprobable. The two ends of a path may both belong to $X_v$, so their contributions need not be independent. Instead we count trials by path components. A component with $s$ ends in the test, $s\in\{1,2\}$, contributes a variable of range at most $s$. As each of these ends accounts for one missing incidence, the sum of squared ranges is at most $2m$.

Consequently, for $m>0$, the probability that either count exceeds $m/2+c\sqrt{mt}$ is at most
\begin{equation}\label{splitprob}
 2\exp\left(-\frac{2c^2mt}{2m}\right)=2\D^{-c^2}.
\end{equation}
There is only one two-sided test since the counts sum to $m$. A test reads at most $m$ trials. For this family a trial affects at most $2\D$ tests, since it can change the missing incidences only at its two ends and only for the pair of sets containing its two colors. We omit deterministic tests; their two counts equal $m/2$. All earlier choices are fixed before a new round. The dependency estimates are therefore for the trials of the current round alone.

\medskip
\noindent\textit{Step 1. Balancing blocks of colors.}
Let $h_0$ be the largest power of two not exceeding $q/16$, and write $q=bh_0+r$, where $0\le r<h_0$. Then $q/32<h_0\le q/16$ and $16\le b\le31$. Choose any $bh_0$ colors, partition them into blocks $C_i$ of size $h_0$ indexed by $\mathbb Z_b$, and leave the other $r$ colors unchanged. We claim that we can achieve
\begin{equation}\label{blocktarget}
 m_v(C_i)\le 8.6h_0t\quad\text{for every }v\text{ and }i.
\end{equation}

In one round choose $c\in\mathbb Z_b$ and pair the blocks under the involution $i\mapsto c-i$, leaving fixed blocks alone. Apply the preceding operation to each pair of distinct blocks, with coefficient $1.8$ in~\eqref{splitprob}. Lemma~\ref{lll} gives a choice for which the two counts at every test differ from their average by at most
$\rho=1.8\sqrt{\D(a+1)t}$, by~\eqref{totalmiss}. A fixed block has error zero.

For $j=0,\ldots,16$ use the reflections with $c_0=0$ and
\[
 c_j=c_{j-1}-2^{16-j}\pmod b\qquad(1\le j\le16).
\]
We use the powers in decreasing order so that errors from the first few rounds are averaged over consecutive indices in the last rounds. Let $z_{-1}$ be the original count vector and define the ideal averages by
\[
 z_j(i)=\tfrac12\bigl(z_{j-1}(i)+z_{j-1}(c_j-i)\bigr).
\]
For $j\ge1$, the vector $z_{j-1}$ is invariant under $i\mapsto c_{j-1}-i$. Thus $z_{j-1}(c_j-i)=z_{j-1}(i+2^{16-j})$. Expanding all sixteen averages after the first one, the offsets are the subset sums of $2^{15},2^{14},\ldots,1$. Each integer from $0$ to $2^{16}-1$ occurs exactly once before reduction modulo $b$. Each residue occurs at most $\lceil 2^{16}/b\rceil$ times. Since the entries are nonnegative and averaging preserves their sum, each ideal final entry is at most $\lceil 2^{16}/b\rceil\D(a+1)/2^{16}$.

We next bound the accumulated error. It is important here that the two errors made in averaging a pair of blocks have opposite signs. Write the actual vector in each round as the average of the preceding actual vector under the indicated reflection, plus an error vector. Every error vector has sum zero and all its entries lie in $[-\rho,\rho]$. By linearity, its contribution to the last vector is obtained by applying just the subsequent averaging operations to it.

Suppose that $m$ rounds remain. If $m=0$, the contribution to any coordinate is at most $\rho$ in absolute value. If $m\ge1$, the first remaining round makes the vector invariant under its reflection, with sum still zero and entries still in $[-\rho,\rho]$. Each of the next $m-1$ rounds averages this vector with a translate as above. For $m\ge2$, the offsets in these last $m-1$ rounds are the subset sums of $2^j$ for $0\le j\le m-2$. Thus each final entry is the average of $2^{m-1}$ consecutive entries of the vector obtained after the first remaining round. For $m=1$ this is just one entry. Every complete period of $b$ entries sums to zero. If the remainder has length $r'$, its sum has absolute value at most $\rho\min\{r',b-r'\}$, by using its complement in one period. The contribution is therefore at most $\rho\min\{1,b/2^m\}$.

Summing over the seventeen error vectors, we obtain an absolute error of at most
\[
 \rho\sum_{m=0}^{16}\min\{1,b/2^m\}
 \le \rho\left(5+31\sum_{m=5}^\infty 2^{-m}\right)
 <7\rho .
\]
In particular,
\begin{align}
 m_v(C_i)&\le \frac{\lceil 2^{16}/b\rceil}{2^{16}}\D(a+1)+7\rho \notag\\
 &\le \left(1+\frac b{2^{16}}\right)\frac{\D(a+1)}b
      +13\sqrt{\D(a+1)t}.\label{blockbound}
\end{align}
Section~\ref{bound} shows that this is at most $8.6h_0t$, proving~\eqref{blocktarget}.

\medskip
\noindent\textit{Step 2. Reserving the remainder.}
We use the coefficient $1.8$ at every split, pairing the colors of the two halves arbitrarily. Follow a block of size $h_0$ down to a descendant of size $\ell$. Writing $m$ for the parent count and $m'$ for a child count, the estimate
\[
 m'\le m/2+1.8\sqrt{mt}\le(\sqrt{m/2}+1.8\sqrt{t/2})^2
\]
gives, from an initial count $m_0$, the bound
\begin{equation}\label{iteration}
 \sqrt{m_v(C)}\le\sqrt{\ell m_0/h_0}+4.35\sqrt t
\end{equation}
at a descendant $C$ of size $\ell$, since $1.8/(\sqrt2-1)<4.35$. Using the unsquared recurrence at the last six splits gives a count below $50t$ for every single color if $m_0\le8.6h_0t$; see Section~\ref{bound}.

We impose the same tests on the vertices of degree at least $\D-19$ in $X_v$ in both partitions. Each misses at most twenty colors, so the initial count is at most $20\D$. In~\eqref{blockbound} replace $\D(a+1)$ by $20\D$ in the first line and take $\rho=1.8\sqrt{20\D t}$. Each block now has restricted count at most $1.15h_0t$. Continue these tests down to single colors, including the preliminary splits for the colors to be set aside. Section~\ref{bound} shows that the restricted count for any single color is less than $26t$.

If $r>0$, in Step 1 impose also the tests in which each missing incidence at $u$ has weight $1/(q-d_G(u))$. The total weight on $X_v$ is $|X_v|$. Write $m_w$ for the total weight in the parent and $a_P$ for the total weight of the ends of path $P$ in the test. The contribution of $P$ has range at most $a_P\le2$, so $\sum_P a_P^2\le2\sum_P a_P\le2m_w$. This gives the same splitting inequality with $m_w$ in place of $m$. For the dependency count, the number of trials is at most the number of missing incidences, which is at most $\D(a+1)$. Thus~\eqref{blockbound}, with $\D(a+1)$ replaced by $|X_v|$ in the first line and $\rho$ by $1.8\sqrt{\D t}$, bounds the weight in each balanced block by
\begin{equation}\label{reserve}
 0.063|X_v|+0.0041\D .
\end{equation}
Split one block down to individual colors and set aside $r$ of its colors permanently. Their individual counts satisfy~\eqref{miss}. The total weight in the original block has not changed. Hence~\eqref{reserve} bounds the number of vertices of $X_v$ missing only colors set aside: each contributes one unit. Replace the colors set aside by the $r$ colors left outside the preliminary blocks. This is a change in the partition of the colors, not in the coloring of the graph.

We now have $bh_0$ active colors. If $r=0$, all colors are active and no preliminary pass is needed. At $u\in K$ write $r_u$ for the number of missing active colors. This number will not change. Perform Step 1 on the active colors, including the additional tests restricted to vertices with $r_u=1$. For these tests the initial total is at most $\D$. By~\eqref{blockbound} each balanced block has restricted count at most $1.194h_0$. At every subsequent split impose the full count and both restricted counts. By~\eqref{iteration} the full count and the count restricted to $r_u=1$ at size $\ell$ are at most
\begin{equation}\label{twoD}
 D_2(\ell)=(\sqrt{8.6\ell t}+4.35\sqrt t)^2,\qquad
 D_1(\ell)=(\sqrt{1.194\ell}+4.35\sqrt t)^2,
\end{equation}
respectively. All active blocks are split simultaneously, one level at a time. We next describe the additional tests at each level.

\medskip
\noindent\textit{Step 3. Finding parts containing a unique missing color.}
Let $h_1,h_2$ be the least powers of two at least $32768t,96t$, respectively. Both are smaller than $h_0$. In this step we consider the vertices with at least two active colors missing and split down to size $h_2$. The comparisons in Step 4 for vertices with only one such color missing begin earlier, at size $h_1$. The tests specified for the same round are imposed simultaneously. At the current level let $r_u(C)$ count the active colors missed by $u$ in a part $C$. For $r_u\ge2$ put
\[
 Z_u=\frac1{r_u}\sum_C r_u(C)(r_u(C)-1),
 \qquad T_v=\sum_{u\in X_v:\,r_u\ge2} Z_u .
\]
We first compute the conditional expectation, fixing everything up to the present level. At a vertex $u$ consider a part $C$ with $m=r_u(C)$ missing colors. Of the pairs used to split $C$, let $b_2$ have both colors missing at $u$ and let $b_1$ have exactly one missing there. Thus $m=2b_2+b_1$. A double miss contributes one to each child. Each single miss is at the end of a two-colored path and contributes to a uniformly chosen child. At this one vertex the $b_1$ coins are independent since they concern distinct pairs of colors. Consequently the two child counts are $b_2+Y$ and $b_2+b_1-Y$, where $Y$ has distribution $\operatorname{Bin}(b_1,1/2)$.

Let $R=b_2+Y$. By symmetry $\mathbb E R=m/2$ and $\operatorname{Var}(R)=b_1/4$. Thus the expected number of ordered pairs counted in the two children is
\[
 2\mathbb E[R(R-1)]
 =2\left(\frac{b_1}4+\frac{m^2}4-\frac m2\right)
 =\frac{m(m-1)}2-b_2 .
\]
This identity also holds for $m=0,1$. Summing over all parts and dividing by $r_u$ shows that the new value of $Z_u$ has conditional expectation at most $Z_u/2$. By linearity the new neighborhood total has conditional expectation at most $T_v/2$. We have not assumed that the counts at different vertices are independent.

Let $T'_v$ denote the value of $T_v$ after the split. Write $A_*=a+1$. The summands at the next level lie in $[0,A_*]$ and are read-two, since a path coin affects only its ends. Applying~\eqref{read} after division by $A_*$ gives, except with probability at most $2\D^{-4.41}$,
\[
 T'_v\le T_v/2+
       3\sqrt{A_* T_vt}+6 A_*t
 \le\bigl(\sqrt{T_v/2}+2.5\sqrt{A_*t}\bigr)^2 .
\]
Here are the details of the two estimates. Put $z=T_v$, and write $\mu$ for the conditional mean of the next sum before division by $A_*$. Thus $\mu\le z/2$. Apply~\eqref{read} with read parameter two and deviation $s/A_*$, where $s=3\sqrt{A_*zt}+6A_*t$. The exponent is at least
\[
 \frac{s^2}{A_*(4\mu+4s/3)}\ge\frac{s^2}{A_*(2z+4s/3)}\ge4.41t.
\]
For the last inequality put $x=\sqrt{z/(A_*t)}$. After division by $(A_*t)^2$, the difference between the required two sides is
\[
 (3x+6)^2-4.41\left(2x^2+\frac{4(3x+6)}{3}\right)
 =0.18x^2+18.36x+0.72 .
\]
The second estimate follows on expanding the square, since $5/\sqrt2>3$ and $2.5^2>6$.

Put $y_v=|\{u\in X_v:r_u\ge2\}|/\D$. Since the initial total is at most $A_*y_v\D$, iteration gives at size $h_2$
\[
 T_v/\D\le\left(\sqrt{A_*h_2 y_v/h_0}+9\sqrt{A_*t/\D}\right)^2 .
\]
If $r_u\ge2$ and fewer than two parts contain exactly one missing color at $u$, then $Z_u\ge2/3$: at least $r_u-1$ incidences are in parts containing two or more, and for $r_u=2$ both are. Section~\ref{bound} shows that at most $(0.168 y_v+0.0089)\D$ vertices of $X_v$ fail this test.

\medskip
\noindent\textit{Step 4. Comparing labels during the last splits.}
At size $h_1$ retain the vertices with $r_u=1$ as type one, marking the unique part containing their missing active color. At size $h_2$ retain as type two those vertices with $r_u\ge2$ passing the test of Step 3. At each such vertex mark the first two parts containing exactly one missing color each, in a fixed order. A vertex not retained in either class plays no further role in the comparisons.

From size $h_i$ onwards the label of a retained vertex of type $i$ consists of the current descendants containing the missing colors in its marked parts, in the order of those parts. An interchange within a part preserves the number of colors missing there. Thus each marked part has a unique such descendant. In particular, two retained vertices with equal final palettes have equal values of $r_u$, hence the same type. Their final missing colors determine the same counts in all the parts at their common starting level, so their initial marks and their final labels agree.

For $i=1,2$, let $G_{i,\ell}$ be the graph on the retained vertices of type $i$ at part size $\ell$. Two vertices are adjacent in $G_{i,\ell}$ if they are adjacent in $G$ and have the same label. These graphs can only lose edges. At part size $\ell$ their maximum degrees are at most $D_i(\ell)$ by~\eqref{twoD}, using just the first marked part. Put $f=2^i$, $s=\ell^i$ and
\[
 \Phi_s(d)=\frac1{2+(d-1)/s}.
\]
At its starting size $\ell=h_i$ a retained vertex of type one contributes at least $0.307$ and one of type two at least $0.475$ by~\eqref{twoD} and Section~\ref{bound}. At $\ell=1$ the contribution is $1/(1+d)$.

Fix a retained vertex $u$ of current degree $d$ in $G_{i,\ell}$. Let $d'$ denote its degree after the next split. Each marked part has exactly one color missing at $u$. Its partner is present there, so $u$ is an end of the corresponding two-colored path. Distinct marked parts use different color pairs. The $i$ decisions at $u$ are therefore independent and fair.

Condition on these $i$ decisions. Each current neighbor sharing none of the corresponding coins agrees with the new label of $u$ with probability $1/f$. A coin at $u$ can be shared with at most one other vertex, the other end of its path. If $i=1$, this raises the expected number of agreements above $d/2$ by at most $1/2$. If $i=2$, a neighbor sharing both coins can add at most $1-1/4=3/4$ to the baseline $d/4$, and no other neighbor shares a coin. Otherwise at most two neighbors share one coin each. Each must still agree on one independent fair decision and thus adds at most $1/2-1/4=1/4$. These bounds include the possibility that the two ends of a path necessarily disagree. In either case
\[
 \mathbb E(d'\mid\text{coins at }u)\le 1+(d-1)/f=:\mu .
\]
Let $\mathcal F_u$ record the decisions at $u$. Write $d'=\sum_{j=1}^d Y_j$, where $Y_j$ indicates that the $j$th edge survives. Conditional on $\mathcal F_u$, the $Y_j$ are read-two: any remaining coin enters only at the ends of its path. The product inequality of Section~\ref{reduction} and Hoeffding's lemma give, for $\theta>0$,
\begin{align*}
 \mathbb E\bigl(e^{\theta(d'-\mu)}\mid\mathcal F_u\bigr)
 &\le\mathbb E\bigl(e^{\theta(d'-\mathbb E(d'\mid\mathcal F_u))}\mid\mathcal F_u\bigr)\\
 &\le\prod_{j=1}^d\left(\exp((2\theta)^2/8)\right)^{1/2}
 =\exp(d\theta^2/4).
\end{align*}
The bound does not depend on the values of the coins at $u$. Averaging over these coins gives the same estimate for $\mathbb E e^{\theta(d'-\mu)}$. Thus the estimates for different vertices concern the same unconditional distribution of the current round. The earlier rounds remain fixed throughout.

The choice of $\Phi_s$ makes the change of scale exact:
\[
 2+\frac{\mu-1}{s/f}=2+\frac{d-1}{s}.
\]
For $b\ge1$ and $x\ge0$, $\Phi_b'(x)=-\Phi_b(x)^2/b$ and $\Phi_b''(x)=2\Phi_b(x)^3/b^2>0$. Apply the tangent inequality at $\mu$ with $b=s/f$. Since $\Phi_{s/f}(\mu)=\Phi_s(d)$, we obtain
\[
 \Phi_s(d)-\Phi_{s/f}(d')\le\frac{f(d'-\mu)}{s(2+(d-1)/s)^2}.
\]
For $s\ge2$ we have $d/(2+(d-1)/s)^4\le s/32$, since $2-1/s\ge1.5$ and the derivative of $x/(1.5+x)^4$ has the sign of $1.5-3x$. Its maximum for $x\ge0$ is $1/32$, attained at $x=1/2$. More explicitly, with $c=f/[s(2+(d-1)/s)^2]$ and $\theta>0$,
\[
 \mathbb E\exp\bigl(\theta(\Phi_s(d)-\Phi_{s/f}(d'))\bigr)
 \le \exp(d c^2\theta^2/4)
 \le \exp(\theta^2f^2/(128s)).
\]

For fixed $X_v$, let $x_i\D$ count its retained vertices of type $i$ and write $x=|X_v|/\D$. We have $x_1+x_2\le x$. A coin enters at most $2(\lfloor D_i(\ell)\rfloor+1)\le 2(D_i(\ell)+1)$ loss variables of this type, through its two ends and their neighbors in $G_{i,\ell}$. Applying~\eqref{finner} once more bounds the exponential moment of the sum of the losses by
\[
 \exp\left(\frac{\theta^2 x_i\D(D_i(\ell)+1)f^2}{64s}\right).
\]
 Optimizing Markov's inequality, the loss is at most $\D\sqrt{x_i}\, e_i(\ell)$ except with probability $\D^{-4.41}$, where
\[
 e_i(\ell)=2.1 f\sqrt{\frac{(D_i(\ell)+1)t}{16s\D}}.
\]
Empty sums need no test. For type $i$ we sum over $\ell=h_i,h_i/2,\ldots,2$. Section~\ref{bound} gives $\sum_\ell e_1(\ell)<0.0233$ and $\sum_\ell e_2(\ell)<0.0332$. Since each graph can only lose edges and the contribution at the end of one split is the initial contribution at the next, these losses telescope for each type separately. The sets of vertices of a given type do not change after that type starts. In particular the earlier estimates for type one do not condition on future choices for type two.

By~\eqref{reserve} and Step 3,
\[
 x_1\ge0.937x-0.0041-y_v,\qquad x_2\ge0.832y_v-0.0089,\qquad x_2\le y_v .
\]
The final sum of contributions on $X_v$, divided by $\D$, is therefore at least
\begin{align}
 &0.307x_1+0.475x_2-0.0233\sqrt{x_1}-0.0332\sqrt{x_2}\notag\\
 &\qquad\ge 0.2876x-0.0055-0.0233\sqrt x+0.088y_v-0.0332\sqrt{y_v}\notag\\
 &\qquad\ge 0.2876x-0.0087-0.0233\sqrt x .\label{potential}
\end{align}
For the last line, the minimum of $0.088z^2-0.0332z$ is $-0.0332^2/0.352>-0.0032$.

\medskip
\noindent\textit{Step 5. Choosing vertices not required in the matching.}
Give the retained vertices independent uniform priorities in $[0,1]$. Let $T$ consist of the strict local minima in $G_{1,1}$ and $G_{2,1}$. Adjacent members cannot have identical palettes. At a vertex of final degree $d$ the chance of selection is exactly $1/(d+1)=\Phi_1(d)$. Thus~\eqref{potential} bounds $\mathbb E|X_v\cap T|/\D$ from below. Equal labels at the final level imply a common missing color, so both graphs have maximum degree at most $B$ by~\eqref{miss}. Each priority enters only its own test and those of its neighbors. The indicators are therefore read-$(B+1)$.

There are at most $x\D$ indicators. For $x>0$ the one-sided estimate following~\eqref{read} bounds the probability of a downward deviation exceeding $0.0145\sqrt x\D$ by $\exp(-2(0.0145)^2\D/(B+1))$. By Lemma~\ref{lll} we may avoid all these deviations. As $0.034x+0.0108\ge0.038\sqrt x$, we obtain
\[
 |X_v\cap T|/\D\ge 0.2876x-0.0087-0.038\sqrt x\ge0.2536x-0.0195 .
\]
This holds trivially for $x=0$ and proves~\eqref{samepalette}.

Expand each contracted vertex, restoring the two original ends and their incident edges. All edges formerly incident with the contracted vertex have distinct colors and their number is less than $q$. Give the restored edge any color not among them. Its ends now see only this color in common. No edge at a high vertex has changed color in the expansion, so both~\eqref{miss} and~\eqref{samepalette} still hold.
\end{proof}

\subsection{Permuting colors on a star}
We shall establish the last assertion of Theorem~\ref{tprep} without changing the palette of any high vertex.
\begin{proof}[Proof of Theorem~\ref{tprep}]
Choose $\ph$ by Lemma~\ref{balance} and take $G_1,I,G_1'$ as in Section~\ref{reduction}.
Initially mark the edges of $I$ whose ends have equal palettes. Suppose that for some vertex $x$ and some integer $j$ there are more than $j$ neighbors of $x$ of degree at most $j$ incident with marked edges. Let $Y$ consist of all these neighbors. Note that $d(x)\ge|Y|>j\ge d(u)$ for each $u\in Y$. In particular, no edge from $x$ to $Y$ belongs to $G_1$.

On $Y$ draw an arc from $u$ to $w$ if the color of $xw$ is missing at $u$. The $|Y|$ edges from $x$ to $Y$ have distinct colors and $u$ sees at most $j$ colors. Thus every vertex has positive outdegree. Take a directed cycle $u_1\ldots u_su_1$ and simultaneously give $xu_i$ the former color of $xu_{i+1}$, where $u_{s+1}=u_1$. The colors at $x$ are permuted and the new color at each $u_i$ was missing there. The coloring remains proper.

Unmark every marked edge incident with a vertex of the directed cycle. If one end alone changes palette, equality is broken. If both change, they lose distinct colors from their common palette and gain colors outside it. The color lost at one end remains at the other. No such end can ever again be a leaf in this operation, since $I$ is a matching. It may be a center, but the palette of a center is unchanged. This also explains why an untouched marked edge stays marked even when an end is used as a center.

Each operation removes at least one mark and creates none. At termination write $\ph_0$ for the coloring and $S_0(v)$ for its palettes. The edges still marked are precisely $I_0$. Thus for their set $U$ of ends,
\begin{equation}\label{star}
 |\{u\in N_G(v)\cap U:d_G(u)\le j\}|\le j
 \qquad(v\in V(G),\ j\ge0).
\end{equation}
Only middle vertices can be leaves, and each can be a leaf at most once. The other assertions follow from Lemma~\ref{balance}.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{tsel}}{2.2}}\label{selection}
In this section, we shall first specify vertices to be covered and then rule out pairs of edges whose simultaneous selection could create equal palettes. All palettes in the choice of the matching refer to $\ph_0$.

\subsection{Choosing the vertices to cover}
Define the auxiliary graph $G_2$ by $V(G_2)=K$ and
\[
 E(G_2)=\{uv\in E(G[K]):S_0(u)=S_0(v)\}.
\]
Each high vertex misses at least one color. Since every neighbor in $G_2$ misses this color as well, $\D(G_2)\le B$. Take $T$ from Theorem~\ref{tprep}(3). It is independent in $G_2$. Put $K_0=K\setminus T$ and $G_3=G-(E(G_2)\cup E(G_1))$. Each vertex loses at most $B+k$ incident edges. For $u\in K_0\cup U$ put $w(u)=\D/d_{G_3}(u)$. By~\eqref{minorineq},
\[
 1\le w(u)\le
 \begin{cases}
 1.0003,&u\in K_0,\\
 2.001,&u\in U.
 \end{cases}
\]
Indeed the respective lower bounds on $d_{G_3}(u)/\D$ are $1-2\eps$ and $1/2-2\eps$.

Require all of $K_0$ and one end of each edge of $I_0$, chosen independently and uniformly. We claim that the resulting set $W$ can be chosen so that
\begin{equation}\label{targets}
 \sum_{u\in N_{G_3}(v)\cap W} w(u)\le0.9145\D\qquad(v\in V(G)).
\end{equation}
Fix $v$ and put $x=|N_G(v)\cap K|/\D$. At most $(0.7464x+0.0195)\D$ neighbors of $v$ are in $K_0$. List the vertices of $N_G(v)\cap U$ as $u_1,\ldots,u_m$ in nondecreasing order of degree in $G$. Applying~\eqref{star} with $j=d_G(u_i)$ gives $d_G(u_i)\ge i$. Since $m\le(1-x)\D$ and $d_{G_3}(u_i)\ge d_G(u_i)-(B+k)$,
\[
 w(u_i)\le\frac1{\max\{1/2,i/\D\}-2\eps}
 \le \frac1{\max\{1/2,i/\D\}}+0.00081 .
\]
The second inequality follows from $2\eps/((1/2)(1/2-2\eps))<0.00081$. Each $u_i$ is required with probability $1/2$. Replacing $N_{G_3}(v)$ by $N_G(v)$ only increases the sum. By linearity of expectation and the right endpoint sum for a decreasing function, its expected value divided by $\D$ is at most
\[
 0.747x+0.0196+0.000405+
 \frac12\int_0^{1-x}\frac{ds}{\max\{1/2,s\}} .
\]
The maximum occurs at $1-x=1/(2\cdot0.747)$: the derivative is $0.747-1/(2(1-x))$ for $x<1/2$ and $0.747-1$ for $x>1/2$. The maximum is
\[
 0.747+0.020005+\tfrac12\log(1/0.747)<0.9135 .
\]
For instance $\log(1/0.747)<0.2925$, since $0.747(1+0.2925+0.2925^2/2+0.2925^3/6)>1$.

At most $\D$ independent choices enter this sum, each with range at most $2.001$, even if both ends are neighbors. Hoeffding's inequality gives failure probability at most $\exp(-2(0.001)^2\D/2.001^2)$. Each choice affects at most $2\D$ tests. Section~\ref{bound} verifies Lemma~\ref{lll}, so we fix $W$ as claimed.

\subsection{Eliminating forbidden pairs}
We now exclude choices which would make the two residual sets of old colors equal. We impose the following prohibitions on pairs of edges of $G_3$.
\begin{enumerate}
\item For $uv\in E(G[K])\cup I$ with $d(u)=d(v)$, forbid two disjoint edges $e,f$ at $u,v$, respectively, if
\[
 S_0(u)\setminus\{\ph_0(e)\}=S_0(v)\setminus\{\ph_0(f)\},
\]
where $\ph_0$ is the coloring after the star permutations.
\item For every isolated edge $uv$ of $G[A]$ with $d_G(u)=d_G(v)$, fix an edge other than $uv$ at each end. The common degree is at least two since $G$ has no isolated edge. Forbid the pair if both edges are in $G_3$ and are disjoint. If the two edges have a common end, no matching can contain both of them.
\end{enumerate}

\begin{lemma}\label{few}
Each edge of $G_3$ belongs to at most $44B/21+4$ forbidden pairs.
\end{lemma}
\begin{proof}
Fix an edge $e$ and an end $u$. Suppose first that $u\in K$. Put $r=q-d_G(u)$ and let $D$ be the complement in $[q]$ of $S_0(u)\setminus\{\ph_0(e)\}$. Thus $|D|=r+1$. If a comparison at $uv$ forbids $e,f$ with $f$ at $v$, then $v$ misses exactly $r$ members of $D$. The sole remaining color of $D$ is the color of $f$, which determines $f$ uniquely at $v$.

Count incidences of missing colors in $D$ at the possible neighbors $v$. For $r\ge21$, Theorem~\ref{tprep}(3) bounds their number by $(r+1)B$. Hence there are at most $(1+1/r)B\le22B/21$ choices for $v$. For $1\le r\le20$, each $v$ has degree at least $\D-19$, so the same count gives at most
\[
 (1+1/r)26t\le52t\le22B/21
\]
choices. The last inequality follows from $B\ge50t$.

Comparisons on edges of $I$ and the fixed pairs for isolated edges of $G[A]$ add at most two choices per end. Indeed each such family is a matching, and for a comparison on $I$ the residual palette fixes the color of $f$ as above. Summing over both ends gives the result.
\end{proof}

\subsection{Sampling the candidate edges}
Let $G_4$ be the graph with vertex set $E(G_3)$ in which two edges of $G_3$ are adjacent precisely when they form a forbidden pair. By Lemma~\ref{few}, $\D(G_4)+1\le44B/21+5<106t$. Put $p=1/(289t)$ and $L=p\D$. Since $106e<289$, Lemma~\ref{shear} with $d=\lfloor 44B/21+4\rfloor$ gives a random independent set $Z$ of $G_4$ with marginal $p$. Let $G_3'$ be the spanning subgraph of $G_3$ with edge set $Z$. As a forbidden pair consists of disjoint edges, $\partial_{G_3}(v)$ is independent in $G_4$ for every $v\in V(G)$. Its indicators are therefore mutually independent.

Write $d'(u)=d_{G_3'}(u)$ and $\mu_u=pd_{G_3}(u)=L/w(u)$ for $u\in W$.

\begin{lemma}\label{sample}
One can choose $G_3'$ without forbidden pairs so that $d'(u)\ge0.933\mu_u$ for $u\in W$ and
\[
 \sum_{u\in N_{G_3'}(v)\cap W}1/d'(u)\le1-0.002
 \qquad(v\in V(G)).
\]
\end{lemma}
\begin{proof}
We first replace $1/d'(u)$ by $1/\mu_u$ and then bound the total error at a vertex. The second step avoids charging each neighbor the largest possible degree error.

\medskip
\noindent\emph{The star at $v$.}
Let $Y_v=\sum_{u\in N_{G_3'}(v)\cap W}w(u)$. Every star is independent in $G_4$. The expected weight is at most $0.9145L$ by~\eqref{targets}. By~\eqref{weighttail},
\[
 \Pr(Y_v>0.979L)
 \le\exp\left(-\frac{0.0645^2 L}{2\cdot2.001(0.9145+0.0645/3)}\right).
\]
For $v\in W$ the lower tail gives 
\[
 \Pr(d'(v)<0.933\mu_v)\le\exp\left(-\frac{0.067^2 L}{2\cdot2.001}\right).
\]
 Let $E_v$ be the union of these failures, omitting the second for $v\notin W$.

\medskip
\noindent\emph{The neighbors of $v$.}
Write $x_+=\max\{x,0\}$. Let $F_v$ be the event that $Y_v\le L$ but
\begin{equation}\label{deficit}
 \sum_{u\in N_{G_3'}(v)\cap W}w(u)^2(\mu_u-d'(u))_+>0.0175 L^2 .
\end{equation}
We claim $\Pr(F_v)\le e^{-0.33L}$. To see this, fix a possible set $U_v$ of neighbors contributing positive terms. Thus $U_v\subseteq N_{G_3}(v)\cap W$ and $\sum_{u\in U_v}w(u)\le L$, in particular $|U_v|\le L$. Put $I_v=\{vu:u\in U_v\}$. Since $I_v$ is independent in $G_4$, the event $I_v\subseteq Z$ has probability $p^{|U_v|}$. Condition only on this inclusion, not on the degrees or the remaining edges at $v$.

For $e=xy\in E(G_3)$ put $c_e=\sum_{u\in\{x,y\}\cap U_v}w(u)^2$. Then
\[
 \sum_{u\in U_v}w(u)^2d'(u)=\sum_{e\in Z}c_e,\qquad
 p\sum_{e\in E(G_3)}c_e=\sum_{u\in U_v}w(u)^2\mu_u.
\]
Discard the edges in $I_v$ and all their neighbors in $G_4$ from both sums. The first sum can only decrease. The second decreases by at most
\[
 9p\,|U_v|\cdot106t\le4L<0.0002 L^2 ,
\]
since $c_e<9$. For the remaining edges the conditional lower tail~\eqref{shearlower} applies. Its variance parameter is at most
\begin{align*}
 p\sum_{e\in E(G_3)}c_e^2
 &= L\sum_{u\in U_v} w(u)^3+
       2p\sum_{uz\in E(G_3[U_v])}w(u)^2w(z)^2\\
 &\le (2.001^2+p\,2.001^2)L^2<4.02L^2.
\end{align*}
Indeed $w^3\le2.001^2w$ and the second sum, including $2p$, is at most $p(\sum_{u\in U_v} w(u)^2)^2$. Write $R$ for the remaining edge set and $A_{U_v}$ for the event that $F_v$ occurs and $U_v$ is exactly the set of neighbors contributing positive terms in~\eqref{deficit}. The bound on the discarded weight gives
\[
 A_{U_v}\subseteq\{I_v\subseteq Z\}\cap
 \left\{p\sum_{e\in R}c_e-\sum_{e\in R\cap Z}c_e>0.0173L^2\right\}.
\]
For fixed $U_v$, the two events on the right are independent by Lemma~\ref{shear}, since $R$ and $I_v$ are disjoint and no edge of $G_4$ joins them. Hence~\eqref{shearlower} and Section~\ref{bound} give
\[
 \Pr(A_{U_v})\le p^{|U_v|}\exp\left(-\frac{0.0173^2L^2}{2\cdot4.02}\right)
 \le p^{|U_v|}e^{-1.33L}.
\]
If the variance parameter is zero, $A_{U_v}$ is impossible. Summing over $U_v$ costs at most 
\[
 \sum_{U_v} p^{|U_v|}\le(1+p)^\D\le e^L.
\]
 In particular $\Pr(F_v)\le e^{-0.33L}$.

\medskip
\noindent\emph{Combining the estimates.}
Join two events if their determining edge sets intersect or are joined by an edge of $G_4$. By Lemma~\ref{shear}, each event is independent of the entire family outside its closed neighborhood: take the union of their determining sets. Section~\ref{bound} verifies the asymmetric local lemma, so that all events can be avoided at once.

Now $d'(u)\ge0.933\mu_u$ for each $u\in W$. Hence
\[
 \frac1{d'(u)}\le\frac{w(u)}L+
 \frac{w(u)^2(\mu_u-d'(u))_+}{0.933L^2}.
\]
Since $Y_v\le 0.979L$, the sum over the required neighbors of $v$ is at most $0.979+0.0175/0.933\le1-0.002$.
\end{proof}

Apply Lemma~\ref{hall} to $G_3'$ with $\eta=0.002$. Indeed $d'(u)\ge0.933L/2.001\ge1/\eta$ on $W$ by Section~\ref{bound}. We obtain a matching $M$ covering $W$.

\begin{proof}[Proof of Theorem~\ref{tsel}]
Give $M$ the new color $q+1$. Consider any $uv\in E(G[K])\cup I$ of equal end degrees. If just one end is covered, it alone sees the new color. If neither is covered, their old palettes were different: $T$ is independent in $G_2$ and $W$ meets every edge of $I_0$. If $uv\in M$, then $uv\notin E(G_2)\cup E(G_1)$, so the palettes were unequal and both lost the same color. If two distinct matching edges cover $u$ and $v$, Lemma~\ref{sample} rules out equality. \par
Finally, for an isolated edge $uv$ of $G[A]$ of equal end degrees, the two fixed edges cannot both be in $M$. Either one is outside $G_3$, or they meet, or they are a forbidden pair. Thus at least one retains its color. This color was absent at the opposite end and cannot be introduced there by the new matching. The conclusion holds also if the isolated edge itself was selected.

\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{tfin}}{2.3}}\label{finish}
In this section, we shall complete the coloring by counting partial assignments. The small-vertex recoloring is related to that of Joret and Lochet~\cite[Section 4]{JL}. Here some lists can be sublinear in $\D$ and some of the edges whose ends must be distinguished are themselves fixed.

\subsection{The edges to be recolored}
We use two disjoint sets of variable edges: the edges of $G_1'$ and the non-isolated edges of $G[A]$. Remove the colors of all variable edges before making any new assignments. In particular, if $M$ meets a non-isolated component of $G[A]$, any edge of $M$ in that component loses its temporary color $q+1$. This causes no difficulty: neither end is high or middle, and neither is incident with an isolated edge of $G[A]$. No distinction required by Theorem~\ref{tsel} can be affected. The two sets of variable edges have disjoint sets of ends. Thus coloring one set cannot change any palette at an end of an edge of the other set. Comparisons of vertices of different degrees do not couple the two problems, since properness alone distinguishes them.

For $uv\in E(G_1')$ take as its fixed list the set of all old colors missing at both ends under $\ph_0$. The edge $uv$ is close and the palette at each end has lost at most one color and gained at most one color by Theorem~\ref{tprep}(1). In particular $|S_0(v)\setminus S_0(u)|\le 2k+8$. Indeed, a color contributing to $S_0(v)\setminus S_0(u)$ either contributed to $S_\ph(v)\setminus S_\ph(u)$, was gained at $v$ or was lost at $u$. The last two possibilities contribute at most one each. The number of common missing colors is
\[
 q-|S_0(u)\cup S_0(v)|=q-d(u)-|S_0(v)\setminus S_0(u)|\ge a+1-(2k+8).
\]
No such color can occur on any fixed incident edge after coloring $M$: the only new color introduced so far is $q+1$. At most $2k$ further choices are excluded by previously assigned incident edges.
In detail, each endpoint has at most $k-1$ other incident edges in $G_1'$. Even before using this saving, the list contains at least $(12k+7)+1-(2k+8)=10k$ colors, leaving at least $8k$ after the exclusions. The list is not recomputed later. This is essential when some edges are erased in the counting proof. For a non-isolated edge of $G[A]$ use all $\D+2$ colors, subject to properness. At most $(d(u)-1)+(d(v)-1)$ colors are excluded at such an edge $uv$, so the number of choices is at least $\D+4-d(u)-d(v)>2\eps\D$. Thus in either case, after any proper partial assignment, each unassigned edge has at least $8k$ choices respecting properness.

Among middle vertices it suffices to compare close pairs. Between $\ph$ and the final coloring at most $k+2$ incident colors at a middle vertex can be lost, and at most $k+2$ can be gained. Indeed, a star center may change the colors of several edges without changing its palette at all. A middle vertex used as a leaf changes its palette at most once. At most one further color is replaced by $M$ and at most $k$ by $G_1'$. If the final palettes at $u,v$ are equal, each color of $S_\ph(u)\setminus S_\ph(v)$ must either have disappeared at $u$ or have been gained at $v$. Hence 
\[
 |S_\ph(u)\setminus S_\ph(v)|\le(k+2)+(k+2)=2k+4.
\]
 If neither end of a close edge $xy$ is incident with $G_1'$, each end has degree at most one in $G_1$. Since $1<k$, maximality forces $xy\in E(G_1)$; thus $xy\in I$, and its ends have already been distinguished. As $G_1'$ has no isolated edge, all other close pairs have some edge of $G_1'$ at one end distinct from their common edge. In the small case we compare just the non-isolated equal-degree edges of $G[A]$. Every such edge has a second incident variable edge at one of its ends, by the meaning of non-isolation. Comparisons between an isolated component and another component of $G[A]$ do not arise.

\subsection{Counting partial assignments}
We shall bound the number of extensions lost when one more edge is assigned a color. Fix either set $F$ of variable edges. Write $F(x)=F\cap\partial_G(x)$ and $r(x)=|F(x)|$. For each comparison $xy$ specified above put
\[
 D_{xy}=(F(x)\cup F(y))\setminus\{xy\}.
\]
In comparing the two palettes we omit $xy$ from both sides, whether it is fixed or variable. Indeed, in any proper completion the color on $xy$ occurs nowhere else at $x$ or $y$. Adding that color to both reduced palettes cannot change whether they are equal.

For $S\subseteq F$ and an assignment $\psi$ on $S$ together with the fixed edges, write $S_\psi(x;y)$ for the colors of the currently colored edges at $x$ other than $xy$. For each comparison with $D_{xy}\subseteq S$, the required test is
\[
 S_\psi(x;y)\ne S_\psi(y;x).
\]
No test is imposed when $D_{xy}\not\subseteq S$. In the first case every edge contributing to either reduced set has its final color for this assignment, even if $xy$ is still unassigned. Let $c(S)$ be the number of proper assignments on $S$ from the stipulated lists that extend the fixed coloring and pass these tests. This definition makes no reference to the order in which the edges of $S$ are assigned. In particular a valid assignment on $S$ restricts to a valid one on each $S'\subseteq S$: a test required on $S'$ was already required on $S$ and uses exactly the same colors. Tests with $D_{xy}=\varnothing$ have already been settled, so $c(\varnothing)=1$.

\begin{lemma}\label{ext}
Let $\lambda=5k$. For every $S\subseteq F$ and $f\in S$,
\begin{equation}\label{count}
 c(S)\ge\lambda c(S\setminus\{f\}).
\end{equation}
\end{lemma}
\begin{proof}
We argue by induction on $|S|$.
There is no assertion for $S=\varnothing$. Assume the inequality for every proper subset of $S$ and every edge in that subset. In particular $c(S\setminus\{f\})>0$ for each $f\in S$ by adding its edges successively from the empty assignment. For a singleton $S$, this positivity is simply $c(\varnothing)=1$, and the two erasures below cannot arise since they require at least $k-1>1$ assigned edges. Fix $f\in S$. Call an assignment counted by $c(S\setminus\{f\})$ a parent. Each parent has at least $8k$ choices of color at $f$ respecting the list and properness. Consider only the first $8k$ such colors in their natural order. This restriction applies only to the extensions counted at the present step, not to the definition of $c$.

Any unsuccessful extension fails a test $xy$ with $f\in D_{xy}\subseteq S$. In particular $f\ne xy$. Name the ends so that $f=xz$; then $z\ne y$ since $G$ is simple.
The orientation is forced: $f$ cannot meet both $x$ and $y$ without being $xy$. A test that was already imposed in the parent uses no color of $f$ and cannot be the cause of failure. For every new test all edges other than $xy$ at its two ends are now colored, including any that are fixed. The following bounds may count an unsuccessful extension more than once.

\medskip
\noindent\textit{Case 1. $r(x)<k$ and $r(y)<k$.}
In the middle case, $d_{G_1}(x)<k$ whenever $d_{G_1'}(x)<k$, and similarly for $y$. Indeed, a vertex either has the same degree in the two graphs or is incident with an isolated edge of $G_1$ and has degree one in $G_1$. As $xy$ is close, maximality gives $xy\in E(G_1)$. In the small case $xy\in F$. Thus for each end of $f$ there are at most $k$ comparisons of this kind. Once the parent is fixed, the reduced palette at $y$ is known. Equality is possible only if this palette contains the reduced palette already at $x$ and has precisely one additional color. This determines the color of $f$.
More explicitly, if the parent is $\psi$, the new color must be the unique member of $S_\psi(y;x)\setminus S_\psi(x;y)$. The conclusion is an upper bound even if the forced color is unavailable at $z$. At most $2k$ extensions per parent are lost in this case.

\medskip
\noindent\textit{Case 2. $r(x)\ge k$.}
Fix the comparison $xy$. Erase $f$ and $k-2$ other edges of $F(x)\setminus\{xy,f\}$ chosen in a fixed order, independently of the coloring. This is possible because $r(x)\ge k$, and all these edges belong to $S$ by the choice of the test. Denote the erased set by $Q$. The remaining assignment is counted by $c(S\setminus Q)$, since $f\in Q$ and it is a restriction of the valid parent. This argument does not assume that the failed extension was valid.

The reduced palette at $y$ is intact, as no erased edge meets $y$. Subtracting the colors still present at $x$, with $xy$ omitted, determines the set of $k-1$ erased colors. They are distinct, so at most $(k-1)!$ orders are possible.
For a fixed comparison, the set of erased edges is fixed before inspecting any colors. If $\psi$ denotes the retained assignment, the colors to restore are exactly $S_\psi(y;x)\setminus S_\psi(x;y)$. Failure to obtain $k-1$ distinct colors means the retained assignment has no preimage for this test. Assigning the colors in a specified order to the fixed edges recovers at most one extension, since all other colors were retained. A permutation violating some list or properness constraint can be counted harmlessly in this upper bound. To compare the numbers of assignments, add the edges of $Q\setminus\{f\}$ one by one to $S\setminus Q$. All intermediate sets are proper subsets of $S$, so induction gives
\begin{equation}\label{erase}
 c(S\setminus Q)\le\lambda^{-(|Q|-1)}c(S\setminus\{f\}).
\end{equation}
Consequently the loss for this comparison is at most 
\[
 (k-1)!\lambda^{-(k-2)}c(S\setminus\{f\}).
\]

To make the induction in~\eqref{erase} explicit, if $Q\setminus\{f\}=\{e_1,\ldots,e_j\}$, put $S_i=(S\setminus Q)\cup\{e_1,\ldots,e_i\}$. Then $S_i\subseteq S\setminus\{f\}$ for every $i$. Apply the induction hypothesis with edge $e_i$ in $S_i$ to get $c(S_i)\ge\lambda c(S_{i-1})$, and multiply these $j=|Q|-1$ inequalities. In Case 2 this gives $j=k-2$; the same argument in Case 3 gives $j=k-1$.

\medskip
\noindent\textit{Case 3. $r(x)<k$ and $r(y)\ge k$.}
Erase $f$ and the first $k-1$ edges in a fixed ordering of $F(y)\setminus\{xy\}$. Again $f\in Q\subseteq D_{xy}\subseteq S$, now with $|Q|=k$. The remaining assignment is a restriction of the valid parent and is therefore counted by $c(S\setminus Q)$. Unlike Case 2, we do not yet know the reduced palette at $x$. We first recover the color of $f$.

Let $A_f$ be the set of colors available at $f$ in the parent and $A'_f$ the set available at $f$ in the remaining assignment. These sets are determined by the fixed list and properness only. The edges erased in addition to $f$ all meet $y$ and none is $xy$. Since $f=xz$, only the edge $yz$, if present, can meet $f$. Hence
\[
 A_f\subseteq A'_f,\qquad |A'_f\setminus A_f|\le1.
\]
Even though the parent is not known, we can compute $A'_f$. The color chosen at $f$ was one of the first $8k$ in $A_f$ and is therefore among the first $8k+1$ in $A'_f$.
Indeed, deleting colors from neighboring edges cannot forbid a previously available color. At most the former color of $yz$ can enter the list of available colors, and it need not enter if still excluded elsewhere. Inserting at most one color before the chosen color in the natural order increases its rank by at most one. We need the rank, not the identity of the possibly released color. This is why we restricted the extensions at the start of the proof.

Once this color is specified, the reduced palette at $x$ is known, since none of the other erased edges meets $x$. Equality of the reduced palettes determines the missing set at $y$, leaving at most $(k-1)!$ orders.
After the chosen color has been restored at $f$, write $\psi$ for this augmented assignment. The set to be restored at $y$ is now $S_\psi(x;y)\setminus S_\psi(y;x)$. The simplicity of $G$ ensures that none of the remaining $k-1$ edges can change $S_\psi(x;y)$. Specifying the rank at $f$ and a permutation of this difference determines the entire failed extension, including its parent. As in Case 2, invalid reconstructions can be discarded. For each remaining assignment there are thus at most $(8k+1)(k-1)!$ possibilities. By~\eqref{erase} the loss for this comparison is at most
\[
 (8k+1)(k-1)!\lambda^{-(k-1)}c(S\setminus\{f\}).
\]

There are at most $2\D$ new tests, since each involves a neighbor of one of the two ends of $f$.
Case 1 was already bounded by $2k$ per parent. For the other two cases we bound the number of comparisons of each type separately by $2\D$, even though their union also has this bound. There is no assumption that the classes of unsuccessful extensions for different tests are disjoint. Dividing the total loss by $c(S\setminus\{f\})$, which is positive by induction, gives at most
\begin{align}
 &2k+2\D(k-1)!\left(\lambda^{-(k-2)}+(8k+1)\lambda^{-(k-1)}\right)\notag\\
 &\hspace{10mm}=2k+2\D(\lambda+8k+1)\frac{(k-1)!}{\lambda^{k-1}}<2.8k .\label{loss}
\end{align}
The last inequality is verified in Section~\ref{bound}. Of the $8kc(S\setminus\{f\})$ extensions considered, more than $5kc(S\setminus\{f\})$ survive. Distinct extensions give distinct assignments since restriction recovers the parent.
In particular we count successful assignments \emph{on} $S$, not successful histories of a fixed sequence of insertions. The lower bound is 
\[
 (8k-2.8k)c(S\setminus\{f\})=5.2kc(S\setminus\{f\}),
\]
 which is stronger than required. This proves~\eqref{count}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tfin}]
Lemma~\ref{ext} gives $c(F)\ge\lambda^{|F|}>0$ for each of the two problems. No variable edge of one problem has an end in the other. The two assignments therefore yield a proper coloring, and the comparisons just checked give the desired distinctions.
\end{proof}

\section{An upper bound on \texorpdfstring{$\D_0$}{the threshold}}\label{bound}
In this section, we shall verify that $\D_0=2\cdot10^8$ suffices in Theorem~\ref{main}. We check each application of the local lemma and the last counting estimate separately. The argument gives a sufficient value of $\D_0$, not the least possible value.

\subsection{Uniform bounds}
Let $t_0=\log(2\cdot10^8)$. Then $19.113<t_0<19.114$. We have $a+1\le\max\{152,6t+20\}<7.96t$, $B<50t+1$ and $44B/21+5<106t$. Since $e^{\alpha t}/t^j$ increases for $\alpha t>j$, it follows that
\begin{equation}\label{numeric}
 \D/t^2\ge 2\cdot10^8/19.114^2>547000,\qquad
 \sqrt{t/\D}<0.0003092 .
\end{equation}
In particular, since $k\le t$,
\begin{equation}\label{minorineq}
 2(B+k)/\D\le\eps,\quad a/\D\le\eps,\quad
 2\eps\D\ge8k,\qquad \eps=0.0001 .
\end{equation}

\subsection{Bounds at the successive partitions}
We first verify the estimates for the four kinds of counts. Since $bh_0=q-r>q-h_0$, we have $\D/(bh_0)<1+1/b\le17/16$. Also $h_0>q/32>65536t>h_1>h_2$. In~\eqref{blockbound}, the coefficient $13$ bounds $7\cdot1.8$. Using $(1+31/65536)17/16<1.064$ gives
\[
 \frac{m_v(C_i)}{h_0t}\le 1.064\cdot7.96+13\cdot32\sqrt{7.96/\D}<8.6 .
\]
For the counts restricted to vertices missing at most twenty colors in total or exactly one active color, divide by $h_0$ instead. With $j=20$ and $j=1$, respectively, the upper bounds are
\[
 1.064j+13\cdot32\sqrt{jt/\D}
 <\begin{cases}1.15t,&j=20,\\1.194,&j=1.\end{cases}
\]
For the weighted count, $(1+31/65536)/16<0.063$ and $13\sqrt{t/\D}<0.0041$.

To bound the count at a single color, start at part size $64$. By~\eqref{iteration} the full count divided by $t$ is at most $(8\cdot2.933+4.35)^2$; for the vertices missing at most twenty colors the corresponding bound is $(8\cdot1.073+4.35)^2$. Indeed, $\sqrt{8.6}<2.933$ and $\sqrt{1.15}<1.073$. Iterating $z\mapsto z/2+1.8\sqrt z$ six times and rounding upwards after each step gives, respectively,
\[
\begin{array}{rrrrrr}
436.88&256.07&156.84&100.97&68.58&49.20\\
106.93&72.08&51.33&38.57&30.47&25.18 .
\end{array}
\]
Each step follows by checking $z'\ge z/2$ and $(z'-z/2)^2\ge3.24z$. This gives the bounds $B$ and $26t$.

For Step 3 use $h_2<192t$, $h_0>\D/32$ and $(a+b)^2\le1.25a^2+5b^2$. The proportion discarded, relative to $\D$, is at most
\begin{align*}
 \frac32\left(\sqrt{\frac{7.96\cdot192\cdot32\,t^2 y_v}{\D}}+
             9\sqrt{\frac{7.96t^2}{\D}}\right)^2
 &\le\frac{3\cdot7.96}{2\cdot547000}
 (1.25\cdot192\cdot32y_v+5\cdot81)\\
 &<0.168y_v+0.0089 .
\end{align*}
To bound the initial contributions in Step 4, observe that
\[
 \frac{D_1(h_1)}{h_1}
 \le(\sqrt{1.194}+4.35/\sqrt{32768})^2<1.25,\qquad
 \frac{D_2(h_2)}{h_2^2}
 \le\frac{(\sqrt{8.6}+4.35/\sqrt{h_2})^2}{96}<0.097.
\]
Here $h_2>1800$. Thus $\Phi_{h_1}(d)>1/3.25>0.307$ for type one and $\Phi_{h_2^2}(d)>1/2.097>0.475$ for type two.

The sums of $\ell^{-1/2}$ and $\ell^{-1}$ over $\ell=2,4,\ldots,h_i$ are bounded by $2.415$ and one. Since $\sqrt{D_i(\ell)+1}\le\sqrt{D_i(\ell)}+1$ and $4.35+1/\sqrt t<4.59$, we obtain
\begin{align*}
 \sum_\ell e_1(\ell)&\le1.05\sqrt{t/\D}
 \left(\sqrt{1.194}\log_2(65536t)+4.59\sqrt t\cdot2.415\right)<0.0233,\\
 \sum_\ell e_2(\ell)&\le2.1\sqrt{t/\D}
 \left(\sqrt{8.6}\cdot2.415+4.59\right)\sqrt t<0.0332 .
\end{align*}
For the numerical estimates use $\log_2(65536\cdot19.114)<21$, $\sqrt{19.114}<4.373$ and~\eqref{numeric} at $t_0$. The functions $te^{-t/2}$ and $\sqrt t\log(65536t)e^{-t/2}$ decrease for $t\ge19$, by logarithmic differentiation.

\subsection{Simultaneous choices at a split}
We apply Lemma~\ref{lll} separately at each round, fixing all earlier choices. The tests in Steps 1 and 2, including the restricted and weighted counts, have failure probability at most $2\D^{-3.24}$ by~\eqref{splitprob}. All other tests have failure probability at most $2\D^{-4.41}$. For the final priority test this follows from
\[
 \frac{2(0.0145)^2\D}{B+1}\ge\frac{2(0.0145)^2\D}{51t}>4.41t
\]
by~\eqref{numeric}. We must check the two classes together, since type one is already compared while type two is still being chosen.

Put $D_*=6000t^2$. For $\ell\le h_i$ we have $D_i(\ell)+1\le D_*$: substitute $h_1<65536t$ and $h_2<192t$ in~\eqref{twoD}, using $t>19$. Each test of the first class reads at most $\D(a+1)$ trials and each trial occurs in at most $8\D$ such tests. Indeed, only the two ends of a path can affect a count, each lies in at most $\D$ sets $X_v$, and each of the four kinds of counts uses just one test for the pair of parts concerned.

The same bound of $\D(a+1)$ on the number of trials holds for the sum in Step 3. A loss at one vertex in Step 4 reads at most $2D_*$ trials for its own label and those of its neighbors. A trial affects at most $2D_*$ losses per type, each in at most $\D$ sums. In Step 5 each priority affects at most $B+1$ indicators, each used at most $\D$ times. Thus any test reads at most $8\D D_*$ trials and each trial occurs in at most $8\D D_*$ tests of the second class.

Assign the parameters $4\D^{-3.24}$ and $4\D^{-4.41}$ to the two classes. The sum of the parameters over the neighbors of any event is at most
\[
 8\D D_*\bigl(8\D\cdot4\D^{-3.24}+8\D D_*\cdot4\D^{-4.41}\bigr)
 =256D_*(\D^{-1.24}+D_*\D^{-2.41})<0.04 .
\]
Both terms decrease for $t\ge19$. At the endpoint use $D_*<2.20\cdot10^6$, $\D^{0.24}>90$ and $\D^{0.41}>2000$. Thus the product of the factors $1-x_A$ is greater than $0.96$, more than the required $1/2$.

\subsection{Choosing the matching}
For~\eqref{targets}, the exponent $2(0.001)^2\D/2.001^2$ exceeds $4t$ by~\eqref{numeric}. Counting the test itself gives at most $2\D^2$ dependent tests, so the symmetric local lemma applies. For Lemma~\ref{sample} we use $L=\D/(289t)>36200$ and $L/t>1890$. The three exponent estimates are
\[
 \frac{0.0645^2\cdot1890}{4.002(0.9145+0.0645/3)}>2.08,\qquad
 \frac{0.067^2\cdot1890}{4.002}>2.08,\qquad
 \frac{0.0173^2\cdot36200}{8.04}>1.33 .
\]
Also $9p\cdot106t<4$, $4/L<0.0002$ and $2.001^2(1+p)<4.02$. Hence the two probabilities in Lemma~\ref{sample} satisfy $\Pr(E_v)\le2\D^{-2.08}$ and $\Pr(F_v)\le e^{-0.33L}$. Assign $x=\D^{-2}$ to $E_v$ and $y=e^{-0.06L}$ to $F_v$.

An event $E_v$ uses one star, whereas $F_v$ uses the stars centered in $N_{G_3}(v)\cup\{v\}$. An edge belongs to two stars and at most $2(\D+1)$ of the latter unions. Its closed neighborhood in $G_4$ has size at most $106t$. Thus, putting $D'=212t\D$, the numbers of neighbors of the two kinds are at most $D'$ and $D'(\D+1)$ for an event $E_v$, and $D'(\D+1)$ and $D'(\D+1)^2$ for an event $F_v$.

We have $D'x<0.001$, $D'(\D+1)x\le213t<0.113L$ and $D'(\D+1)^2y<0.001$ since $y<\D^{-10}$. Using $1-z\ge e^{-2z}$ for $0\le z\le1/2$, the two products in Lemma~\ref{lll}, including the event's own parameter, are at least $xe^{-0.004}$ and $ye^{-0.226L-0.002}$, respectively. These exceed $2\D^{-2.08}$ and $e^{-0.33L}$ as required.

\subsection{The last recoloring}
For a middle edge the number of available colors is at least $a+1-(2k+8)-2k=8k$, and for a small edge we use~\eqref{minorineq}. To verify~\eqref{loss}, use $\D\le e^{2k}$ and divide the loss beyond Case 1 by $k$. It is at most
\[
 R_k=2e^{2k}(13+1/k)\frac{(k-1)!}{(5k)^{k-1}} .
\]
Since $(1+1/k)^k\ge2$,
\[
 \frac{R_{k+1}}{R_k}\le\frac{e^2}5\left(\frac{k}{k+1}\right)^k
 \le \frac{2.719^2}{10}<1 .
\]
Hence $k\ge12$ gives 
\[
 R_k\le R_{12}\le 2\cdot2.719^{24}(13+1/12)\frac{11!}{60^{11}}<0.8.
\]
 Including the loss of $2k$ in Case 1 gives the desired bound.

For completeness, the logarithmic bounds used here can be checked with rational arithmetic. For $0<x<1$ we have
\[
 \log\frac{1+x}{1-x}=2\sum_{i=0}^{9}\frac{x^{2i+1}}{2i+1}+E(x),
 \qquad 0<E(x)\le\frac{2x^{21}}{21(1-x^2)} .
\]
Use $x=1/3,1/9$ for $\log 2,\log(5/4)$ and the identities $\log10=3\log2+\log(5/4)$ and $\log5=2\log2+\log(5/4)$. These give $2.30258<\log10<2.30259$ and $19.113<8\log10+\log2<19.114$. Also $\sum_{i=0}^6 1/i!$ lies between $2.718$ and $2.719-8/(7\cdot7!)$, and the remaining terms in the series for $e$ sum to at most $8/(7\cdot7!)$.

\section*{AI statement}
The authors used ChatGPT Astra 6.2 to help develop the proofs and polish the manuscript. The authors provided input and direction at every stage and take full responsibility for the content of the manuscript.

\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\setlength{\itemsep}{3pt plus 1pt minus 1pt}\setlength{\parskip}{0pt}
\bibitem{ABN} S. Akbari, H. Bidkhori and N. Nosrati, $r$-Strong edge colorings of graphs, \emph{Discrete Math.} \textbf{306} (2006), 3005--3010.
\bibitem{AHJKM} S. Akbari, R. Hosseini Dolatabadi, M. Jamaali, S. Klav\v zar and N. Movarraei, \href{https://doi.org/10.1016/j.ejc.2025.104167}{On the $\Delta$-edge stability number of graphs}, \emph{European J. Combin.} \textbf{127} (2025), 104167.
\bibitem{AS} N. Alon and J. H. Spencer, \emph{The Probabilistic Method}, 3rd ed., Wiley, 2008.
\bibitem{BGLS} P. N. Balister, E. Gy\H ori, J. Lehel and R. H. Schelp, Adjacent vertex distinguishing edge-colorings, \emph{SIAM J. Discrete Math.} \textbf{21} (2007), 237--250.
\bibitem{BM} J. A. Bondy and U. S. R. Murty, \emph{Graph Theory}, Graduate Texts in Mathematics \textbf{244}, Springer, 2008.
\bibitem{BS} A. C. Burris and R. H. Schelp, Vertex-distinguishing proper edge-colorings, \emph{J. Graph Theory} \textbf{26} (1997), 73--82.
\bibitem{LA} G. Chen, F. Folz and S. Shan, A proof of the linear arboricity conjecture for graphs with large constant maximum degree, \href{https://arxiv.org/abs/2612.40224}{arXiv:2612.40224} (2026).
\bibitem{TC} G. Chen, F. Folz and S. Shan, Total coloring of multigraphs, \href{https://arxiv.org/abs/2612.22204v2}{arXiv:2612.22204v2} (2026).
\bibitem{CWW} X. Cheng, B. Wang and J. Wang, The adjacent vertex distinguishing edge choosability of planar graphs with maximum degree at least 11, \emph{Discrete Appl. Math.} \textbf{313} (2022), 29--39. \href{https://doi.org/10.1016/j.dam.2022.01.003}{doi:10.1016/j.dam.2022.01.003}.
\bibitem{CGP} C. T. Conley, J. Greb\'ik and O. Pikhurko, \href{https://doi.org/10.1002/jgt.23155}{Local version of Vizing's theorem for multigraphs}, \emph{J. Graph Theory} \textbf{107} (2024), 693--701.
\bibitem{Doerr} B. Doerr, Probabilistic tools for the analysis of randomized optimization heuristics, \href{https://arxiv.org/pdf/1801.06733v6}{arXiv:1801.06733v6}, 2021.
\bibitem{EL} P. Erd\H os and L. Lov\'asz, Problems and results on 3-chromatic hypergraphs and some related questions, in \emph{Infinite and Finite Sets}, Colloq. Math. Soc. J\'anos Bolyai \textbf{10}, North-Holland, 1975, 609--627.
\bibitem{Fin} H. Finner, A generalization of H\"older's inequality and some probability inequalities, \emph{Ann. Probab.} \textbf{20} (1992), 1893--1901.
\bibitem{F} E. Flandrin, A. Marczyk, J. Przyby\l o, J.-F. Sacl\'e and M. Wo\'zniak, Neighbor sum distinguishing index, \emph{Graphs Combin.} \textbf{29} (2013), 1329--1336.
\bibitem{GHS} Y. Gao, W. He and S. Shan, A proof of the Burris--Schelp Conjecture, \href{https://arxiv.org/pdf/2612.49696}{arXiv:2612.49696} (2026).
\bibitem{GLSS} D. Gavinsky, S. Lovett, M. Saks and S. Srinivasan, A tail bound for read-$k$ families of functions, \emph{Random Structures Algorithms} \textbf{47} (2015), 99--108. \href{https://doi.org/10.1002/rsa.20532}{doi:10.1002/rsa.20532}. \href{https://arxiv.org/pdf/1205.1478}{arXiv:1205.1478}.
\bibitem{GSS} S. Gravier, H. Signargout and S. Slimani, Optimal adjacent vertex-distinguishing edge-colorings of circulant graphs, \emph{Discuss. Math. Graph Theory} \textbf{44} (2024), 1341--1359. \href{https://doi.org/10.7151/dmgt.2508}{doi:10.7151/dmgt.2508}.
\bibitem{GR} C. Greenhill and A. Ruci\'nski, Neighbour-distinguishing edge colourings of random regular graphs, \emph{Electron. J. Combin.} \textbf{13} (2006), R77.
\bibitem{H} H. Hatami, $\D+300$ is a bound on the adjacent vertex distinguishing edge chromatic number, \emph{J. Combin. Theory Ser. B} \textbf{95} (2005), 246--256.
\bibitem{Hoeff} W. Hoeffding, Probability inequalities for sums of bounded random variables, \emph{J. Amer. Statist. Assoc.} \textbf{58} (1963), 13--30. \href{https://doi.org/10.1080/01621459.1963.10500830}{doi:10.1080/01621459.1963.10500830}.
\bibitem{HL} A. E. Holroyd and T. M. Liggett, Finitely dependent coloring, \emph{Forum Math. Pi} \textbf{4} (2016), e9. \href{https://arxiv.org/pdf/1403.2448#page=36}{arXiv:1403.2448}.
\bibitem{HCWH} D. Huang, H. Cai, W. Wang and J. Huo, Neighbor-distinguishing indices of planar graphs with maximum degree ten, \emph{Discrete Appl. Math.} \textbf{329} (2023), 49--60. \href{https://doi.org/10.1016/j.dam.2022.12.023}{doi:10.1016/j.dam.2022.12.023}.
\bibitem{HLW} J. Huo, M. Li and Y. Wang, A characterization for the neighbor-distinguishing index of planar graphs, \emph{Symmetry} \textbf{14} (2022), 1289. \href{https://doi.org/10.3390/sym14071289}{doi:10.3390/sym14071289}.
\bibitem{JL} G. Joret and W. Lochet, Progress on the adjacent vertex distinguishing edge coloring conjecture, \emph{SIAM J. Discrete Math.} \textbf{34} (2020), 2221--2238. \href{https://doi.org/10.1137/18M1200427}{doi:10.1137/18M1200427}.
\bibitem{KP} J. Kwa\'sny and J. Przyby\l o, Asymptotically optimal bound on the adjacent vertex distinguishing edge choice number, \emph{Random Structures Algorithms} \textbf{54} (2019), 768--778.
\bibitem{PRW} C. Pelekis, J. Ramon and Y. Wang, H\"older-type inequalities and their applications to concentration and correlation bounds, \href{https://arxiv.org/pdf/1511.07204v1}{arXiv:1511.07204v1}, 2015.
\bibitem{P} J. Przyby\l o, A note on asymptotically optimal neighbour sum distinguishing colourings, \emph{European J. Combin.} \textbf{77} (2019), 49--56.
\bibitem{Sh} J. B. Shearer, On a problem of Spencer, \emph{Combinatorica} \textbf{5} (1985), 241--245.
\bibitem{Viz} V. G. Vizing, On an estimate of the chromatic class of a $p$-graph, \emph{Diskret. Analiz} \textbf{3} (1964), 25--30 (in Russian).
\bibitem{WH} W. Wang and D. Huang, A characterization on the adjacent vertex distinguishing index of planar graphs with large maximum degree, \emph{SIAM J. Discrete Math.} \textbf{29} (2015), 2412--2431.
\bibitem{WCLM} Yi Wang, J. Cheng, R. Luo and G. Mulley, Adjacent vertex-distinguishing edge coloring of 2-degenerate graphs, \emph{J. Comb. Optim.} \textbf{31} (2016), 874--880. \href{https://doi.org/10.1007/s10878-014-9796-z}{doi:10.1007/s10878-014-9796-z}.
\bibitem{ZWL} L. Zhang, W. Wang and K.-W. Lih, An improved upper bound on the adjacent vertex distinguishing chromatic index of a graph, \emph{Discrete Appl. Math.} \textbf{162} (2014), 348--354.
\bibitem{Z} Z. Zhang, L. Liu and J. Wang, Adjacent strong edge coloring of graphs, \emph{Appl. Math. Lett.} \textbf{15} (2002), 623--626.
\end{thebibliography}
\end{document}